\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hyphens]{url}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
pdfauthor={David Ganz},
pdftitle={Fröberg's series in every degree at and above the critical count},
pdfsubject={Hilbert series of ideals generated by general forms},
pdfkeywords={Fröberg conjecture, general forms, Hilbert series, monomial compression}]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Der}{Der}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newcommand{\ct}{\mathcal C}
\newcommand{\mc}{\mathcal M}
\newcommand{\Rat}{B}
\allowdisplaybreaks[1]
\begin{document}
\title[Fröberg's series at and above the critical count]{Fröberg's series in every degree\\ at and above the critical count}
\author{David Ganz}
\subjclass[2020]{Primary 13D40. Secondary 13A02, 13F20, 05A20}
\keywords{Fröberg's conjecture, general forms, Hilbert series, maximal rank, monomial compression, catalecticants, Pólya urns, strong Lefschetz property}
\begin{abstract}
Let $n=m+1\ge2$, $d\ge1$ and $r\ge2^m$. Over any infinite field, the quotient of a polynomial ring in $n$ variables by $r$ general forms of degree $d$ has Hilbert series given by the positive truncation of $(1-z^d)^r/(1-z)^n$. Its first zero occurs at the least $T\ge d$ with $\binom{T+m}{m}\le r\binom{T-d+m}{m}$, hence by degree $2d-1$. At $r=2^m$ this removes the earlier restrictions on the generating degree and the characteristic.

We bound the average fiber size of a map on sorted monomials over any downset by conditioning on the number of zero cuts. Two splittings of a random monomial give a complementary estimate. In particular, if $2d\le n$, general forms of arbitrary degrees at least $d$ give multiplication maps of maximal rank through degree $2d-1$, regardless of their number.

For $m\ge2$ we give an explicit sufficient count $C_m=2^m(1+O(1/m))$ for the strong Lefschetz property. If the minimum generating degree occurs at least $C_m$ times, multiplication by any nonzero homogeneous form prescribed before choosing the generators has maximal rank in all degrees. We also give separate criteria for a single tuple to work for every equation of a given degree.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}

Write $R=k[x_1,\ldots,x_n]$ with the standard grading, where $k$ is an infinite field and $n=m+1\ge2$. Put
\[
 N_s(j)=\begin{cases}\binom{j+s}{s}& j\ge0,\\0&j<0,\end{cases}
 \qquad N(j)=N_m(j)=\dim_k R_j.
\]
For a list of positive degrees $d_1,\ldots,d_r$, general means on a nonempty Zariski open subset of $\prod_i R_{d_i}$. Fröberg's conjecture \cite{F} predicts that the Hilbert series of $A=R/(f_1,\ldots,f_r)$ for general forms of those degrees is
\begin{equation}\label{series}
 H_A(z)=\sum_{T\ge0}(\dim_k A_T)z^T
 =\left[\frac{\prod_i(1-z^{d_i})}{(1-z)^n}\right]_+ .
\end{equation}
The brackets replace the first nonpositive coefficient and all later coefficients by zero.

\begin{mainthm}\label{main}
For every $n\ge2$, $d\ge1$ and $r\ge2^{n-1}$, equation \eqref{series} holds for $r$ general forms of common degree $d$ over any infinite field. The first zero of the Hilbert function is
\[
 T_*=\min\{T\ge d:N(T)\le rN(T-d)\}\le 2d-1.
\]
\end{mainthm}

The count $2^m$ is the smallest count independent of $d$ that can guarantee vanishing by degree $2d-1$. Indeed
\begin{equation}\label{crit}
 \frac{N(2d-1)}{N(d-1)}
 =\prod_{i=1}^m\frac{2d-1+i}{d-1+i}\le 2^m,
 \qquad \lim_{d\to\infty}\frac{N(2d-1)}{N(d-1)}=2^m.
\end{equation}
For any smaller fixed count, the source of the multiplication map in this degree eventually has dimension less than the target. This explains the term \emph{critical count}. The conjecture also predicts a series for smaller counts, where relations among the forms can enter before vanishing.

Set $d=\min_i d_i$ and consider
\begin{equation}\label{map}
 M_T:\bigoplus_i R_{T-d_i}\longrightarrow R_T,\qquad
 (g_i)_i\longmapsto\sum_i f_i g_i.
\end{equation}
Maximal rank means rank equal to the smaller dimension. Below $2d$ the untruncated coefficient in \eqref{series} is $N(T)-\sum_iN(T-d_i)$. Thus maximal rank up to a surjection in this range gives the whole series, since $A$ is generated in degree one. Our second result is useful even at counts far below $2^m$.

\begin{mainthm}\label{urnintro}
Let $1\le h\le d$. Suppose
\begin{equation}\label{urntest}
 \frac{N(d-h)}{N(d)}\le\frac{n}{2(d-h+n)}.
\end{equation}
For any finite list of degrees at least $d$, the maps \eqref{map} for general forms have maximal rank simultaneously through $2d-h$. In particular, $h=1$ works if $2d\le n$. If $\sum_i N(2d-h-d_i)\ge N(2d-h)$ then \eqref{series} holds.
\end{mainthm}

\subsection{A prescribed extra equation}

Fix a homogeneous polynomial $G$ before choosing the generators. For a linear $G$ this amounts to restriction to a hyperplane. For $G=\ell^a$, the quotient by $G$ measures the cokernel of a power of a single linear operator. These powers can behave differently from multiplication by a general form of degree $a$, especially in small characteristic. To cover both cases we allow any prescribed equation, with or without repeated factors.

\begin{mainthm}\label{fixedmain}
Let $n=m+1\ge3$. Suppose the minimum generating degree $d$ occurs at least $C_m$ times, where $C_m$ is the explicit finite maximum in \eqref{Cm}. All further generating degrees at least $d$ and their multiplicities are arbitrary. For any prescribed finite list of nonzero homogeneous forms $G$ of positive degrees, a general tuple of generators has the following properties simultaneously.
\begin{enumerate}
\item Equation \eqref{series} holds. For each prescribed $G$, of degree $a$, multiplication $G:A_{T-a}\to A_T$ has maximal rank for every $T$, and
\begin{equation}\label{fixedseries}
 H_{A/GA}(z)=\left[
 \frac{(1-z^a)\prod_i(1-z^{d_i})}{(1-z)^n}\right]_+ .
\end{equation}
Each equation is imposed separately on the same quotient $A$.
\item The algebra $A$ has the strong Lefschetz property. In fact a nonzero linear form fixed before choosing the tuple works as a Lefschetz element.
\end{enumerate}
One has $C_m=2^m(1+O(1/m))$.
\end{mainthm}

The coefficients of $G$ may thus be chosen arbitrarily, even when $a<d$. The question of strong Lefschetz for generic forms appears as Problem~G in Fröberg, Lundqvist, Oneto and Shapiro \cite{FLOS}, where it is attributed to Herzog and Popescu. For a related result on simple extensions of strong Lefschetz Gorenstein algebras in characteristic zero see \cite{HP}. Theorem~\ref{fixedmain} gives a sufficient range for the generic-forms question over every infinite field. No Gorenstein assumption is made. The count $C_m$ is an upper bound, and Section~\ref{strong} determines its first correction term separately for even and odd $m$.

There are two useful variations. If the number of variables grows and $d/(n-1)$ stays bounded, Section~\ref{layers} reaches target degree $2d-O(1)$ even after imposing any prescribed $G$, with arbitrary generator counts. To allow $G$ to depend on the generators we must control a whole family of pairs consisting of the tuple and a possible equation. Section~\ref{variable} gives simultaneous surjectivity and injectivity criteria for every degree-$a$ equation on one quotient, with different numerical hypotheses in the two directions.

\subsection{Comparison with previous results}
The low-dimensional results include Fröberg's two-variable case \cite{F}, Anick's theorem in three variables \cite{An} and Vojdanovski's four-variable theorem in characteristic zero \cite{V4}. The following table singles out results closest to Theorem~\ref{main}. The entries concern equal degrees over infinite fields. The fixed-degree thresholds may depend on $d$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.28\linewidth}p{.35\linewidth}p{.30\linewidth}@{}}
\toprule
Work & Range & Conclusion\\
\midrule
Boij, Dannetun and Lundqvist \cite[Thm.~1.2]{BDL} & Fixed $d>1$, $n$ sufficiently large, any $r$ & Through degree $2d-1$\\
Vojdanovski \cite{V2} & Fixed $d$, $n$ sufficiently large, any $r$ & Through degree $2d$\\
Ganz \cite[Thm.~A]{G} & Fixed $n\ge5$, $d$ sufficiently large, characteristic $0$ or $>2d$ & Through $\lfloor(2+\delta_n)d\rfloor$ for some $\delta_n>0$, full for $r\ge2^m$\\
Theorem~\ref{main} & All $n,d$, $r\ge2^m$ & Full series in every characteristic\\
Theorem~\ref{urnintro} with $h=1$ & $2d\le n$, any $r$ & Through degree $2d-1$, also for mixed degrees\\
\bottomrule
\end{tabular}
\end{center}

In the first two rows, \eqref{crit} already gives the whole series for $r\ge2^m$ in the stated regimes. For another explicit criterion, \cite[Thm.~5.2 and Appendix~A]{BDL} treats common degree $d$ through $d+e$ when $0\le e<d$ and $N(d+e)\ge N(e)^2$. The earlier large-degree paper \cite{G} also works in arbitrary characteristic for $r>2^m$ and gives a longer interval for $r<2^m$ in arbitrary characteristic, allowing unequal degrees below the count. At equality it uses a deformation of a configuration indexed by signs. Theorem~\ref{main} removes both restrictions at equality and the large-degree hypothesis above it. It does not address the general problem of relations beyond $2d-1$ for smaller counts.

\subsection{What spanning at the endpoint gives}\label{grid}

There is an earlier reason to expect the number $2^m$. The roots-of-unity construction of Fröberg, Ottaviani and Shapiro \cite[Prop.~1 and Thm.~5]{FOS} in the Waring problem already gives spanning in degree $2d-1$ over the complex numbers, by using their exponent $2$ and their degree parameter $d-1$ for $d>1$. It is useful to give this special case explicitly, both to compare the conclusions and to locate the characteristic issue.

\begin{proposition}\label{signs}
If $k$ has characteristic zero or characteristic greater than $2d-1$ and the two signs are distinct in $k$, the $2^m$ forms
\[
 \big(x_1+\varepsilon_1x_2+\cdots+\varepsilon_m x_{m+1}\big)^d,\qquad
 \varepsilon\in\{-1,1\}^m,
\]
generate the entire degree-$2d-1$ component.
\end{proposition}

\begin{proof}
Set $T=2d-1$. Represent $\lambda\in R_T^*$ by the degree-$T$ polynomial
\[
 F(y)=\lambda\left((y_1x_1+\cdots+y_nx_n)^T\right).
\]
All multinomial coefficients in this expansion are units, so the representation is faithful. Put $f(z)=F(1,z_1,\ldots,z_m)$. If $\lambda$ annihilates the indicated powers times $R_{d-1}$, then $f(\varepsilon+w)$ has no terms of degree below $d$ in $w$. Indeed a term of degree $j<d$ before applying $\lambda$ is divisible by the corresponding linear form to the power $T-j\ge d$. Thus $f$ has multiplicity at least $d$ at every sign vector.

We use the multiplicity form of the Schwartz--Zippel bound \cite[Lemma~8]{DKSS}. A nonzero polynomial of total degree at most $T$ in $m$ variables has sum of multiplicities on the sign grid at most $T2^{m-1}$. For one variable this follows by factoring out the two distinct roots with their multiplicities. In the induction step expand in the last variable with highest power $l$ and leading coefficient $g$ in $m-1$ variables. At a grid point $u$ of the first $m-1$ variables let $s$ be the order of $g$ there. In the expansion around $u$ choose a monomial of degree $s$ with nonzero coefficient in $g$. Its coefficient in the expansion of the whole polynomial is a polynomial of degree $l$ in the last variable. The two multiplicities above $u$ are at most $s$ each plus the respective orders of this coefficient polynomial, so their sum is at most $2s+l$. Sum over $u$ and use $\deg g\le T-l$ to obtain the assertion.

Here $d2^m>(2d-1)2^{m-1}$, so $f$ must be zero. Homogeneity then forces $F=0$ and hence $\lambda=0$.
\end{proof}

This proves one endpoint surjection under the indicated restrictions. Already for $m=4$ and sufficiently large $d$, the critical first zero for general forms is $2d-2$. Spanning in degree $2d-1$ alone leaves both the rank in degree $2d-2$ and the preceding injectivity unsettled. In small characteristic the polynomial representing a functional above can lose coordinates. In characteristic two even the sign vectors coincide. Our dimension count works with the original functional on monomials and never divides by a factorial.

\subsection{Method}
We follow the incidence approach of Hochster and Laksov \cite{HL}, Aubry \cite{Au} and Boij, Dannetun and Lundqvist \cite[\S2]{BDL}, in the dual form used in Vojdanovski \cite[Appendix~A]{V4} and \cite[\S4]{G}. The crucial quantity is the codimension of a product of two complementary kernels. Section~\ref{inc} gives a field-theoretic version of the dimension count. It uses derivations on a field of coefficients, so the argument applies unchanged to pairings in characteristic two.

After compression, a sorted monomial can be split into alternating positions. The smaller of the two resulting cut vectors suffices to control both factors. Section~\ref{coupling} gives the exact criterion for a normalized growth estimate for the square of \emph{any} subspace. When that criterion fails, the normalized estimate itself can be false. Section~\ref{tails} proves a replacement with constant $2^m$ by grouping fibers according to the multiplicity of the smallest possible cut. This proves Theorem~\ref{main} in Section~\ref{finish}. Section~\ref{random} treats the two kernels separately using a Pólya urn and proves Theorem~\ref{urnintro}. The two estimates can be combined within a single list of degrees.

In Section~\ref{subcritical} we estimate product dimensions directly by removing coordinate faces of two compressed sets. For $m\ge2$, $r<2^m$ and $d\ge16m(m-1)2^m$ this gives injectivity through $2d-1$ for every degree list with minimum $d$. The order of this sufficient degree bound in $m$ is sharp up to an absolute factor for the stated uniform injectivity problem. It concerns a shorter interval than the asymptotic theorem in \cite{G}.

For a prescribed hypersurface we specialize to a power $x^a$ of one variable. Section~\ref{filtered} estimates a functional modulo $x^a$ by adjoining its components in descending order of the $x$-exponent. The conditional estimates involve several possible rows of a filtered pairing. An interval inequality determines how to combine these choices without charging the same row too often. Section~\ref{strong} applies this to Theorem~\ref{fixedmain}, and Section~\ref{layers} uses the two random splittings to control the unequal codimensions that occur after reduction modulo $x$. Section~\ref{chains} gives the resulting ranks and Jordan data along chains of prescribed multipliers.

The proof of Theorem~\ref{main} needs only Sections~\ref{inc}--\ref{finish}, omitting the extension to higher powers in Section~\ref{powers}. All counts of monomials and probability comparisons take place over the integers or the reals. In particular none of the rational quantities used in the estimates is interpreted in the coefficient field.

\section{Complementary kernels and the dimension count}\label{inc}

Fix $T\ge d$. Call $i$ active if $d_i\le T$ and put $e_i=T-d_i$. Sums involving only active indices will be indicated by $\sum'$.
For a functional $\lambda\in R_T^*$ over any extension field, define
\[
 K_j(\lambda)=\{a\in R_j:\lambda(aR_{T-j})=0\},\qquad
 k_j=\codim_{R_j}K_j(\lambda)
 \quad (0\le j\le T),
\]
using scalar extension throughout. The ranks $k_j,k_{T-j}$ agree by transposition. They are positive for $\lambda\ne0$ because each degree-$T$ monomial factors in the indicated degrees. A product of subspaces denotes the linear span of their products.

\begin{lemma}\label{count}
Let $b$ be the generic cokernel dimension of $M_T$. If $b>0$, over an extension field there exist a nonzero $\lambda\in R_T^*$ and an integer $C$ such that
\begin{equation}\label{ineq}
 b+\sum_i' k_{e_i}\le C\le
 \codim_{R_T}(K_j(\lambda)K_{T-j}(\lambda))\qquad (0\le j\le T).
\end{equation}
\end{lemma}

\begin{proof}
Take the coefficients $c$ of all the $f_i$ to be independent indeterminates over an algebraic closure $F$ of $k$. Write $a=\sum_iN(d_i)$ for their number. Over $F(c)$ choose a basis $\lambda_1,\ldots,\lambda_b$ of the annihilator of $\operatorname{im} M_T$ and put $\lambda=\sum_{\nu=1}^b u_\nu\lambda_\nu$ with $u_1,\ldots,u_b$ new independent indeterminates. Let $L=F(\lambda)$ be generated by the coordinates of $\lambda$ in the dual monomial basis, and set $C=\trdeg_F L$. Linear independence recovers the $u_\nu$ from $c$ and $\lambda$, so
\[
 a+b=\trdeg_F L(c)=C+\trdeg_L L(c).
\]
For each active $i$, the coefficients of $f_i$ satisfy $k_{e_i}$ independent homogeneous linear equations over $L$, expressing $f_i\in K_{d_i}(\lambda)$. These involve disjoint coefficient blocks. Solving for the pivot coordinates yields $\trdeg_L L(c)\le a-\sum_i' k_{e_i}$.

For the other bound, each $F$-derivation $D:L\to L$ defines a functional $D\lambda$ by applying $D$ to the coordinates of $\lambda$. This map is injective since those coordinates generate $L$. If $f\in K_j(\lambda)$ and $g\in K_{T-j}(\lambda)$ are taken over $L$, then
\[
 0=D(\lambda(fg))=(D\lambda)(fg)+\lambda((Df)g)+\lambda(f(Dg)).
\]
The last two terms vanish by the two kernel conditions. The resulting functionals therefore annihilate $K_jK_{T-j}$.

For completeness, $\dim_L\Der_F(L,L)=C$. In characteristic zero, assign arbitrary derivatives to a transcendence basis and extend by the quotient rule, then through the finite algebraic extension one element at a time. For a minimal polynomial $P$ and root $\alpha$, the forced value $D\alpha=-(DP)(\alpha)/P'(\alpha)$ makes the derivation respect the defining relation. In characteristic $p>0$, take a transcendence basis $X$ and write $a_0=[L:F(X)]$. Frobenius and the perfection of $F$ give $[L^p:F(X^p)]=a_0$, while $[F(X):F(X^p)]=p^C$ by grouping monomials modulo $p$. The tower law gives $[L:L^p]=p^C$. Adjoin generators of $L$ over $L^p$ successively, skipping those already present. Every step has degree $p$, since the new element $\alpha$ satisfies $Z^p-\alpha^p=0$ and a proper monic factor of degree $1\le j<p$ would have coefficient $-j\alpha$ in the preceding field. The $C$ generators so obtained have monomials with individual exponents below $p$ as a basis. Their $p$-power relations thus present the algebra over $L^p$. Arbitrary derivatives on the generators respect these relations, and every derivation kills $L^p\supset F$. This proves the dimension claim and \eqref{ineq}.
\end{proof}

All generic ranks used here are certified by nonzero minors of matrices with entries polynomial in the coefficients over $k$. A product of finitely many such nonzero polynomials is nonzero and has a nonvanishing value over every infinite $k$, by induction on the variables. Hence the conclusions apply simultaneously over the original field in any finite range.

\begin{corollary}\label{weights}
Suppose for each active $i$ there is a number $w_i>0$ with
\[
 \codim_{R_T}(K_{e_i}K_{d_i})\le k_{e_i}/w_i
\]
for every nonzero functional over every extension field.
If $\sum_i'w_i\ge1$ then $M_T$ is generically onto. If $w_i=N(e_i)/N(T)$ for all active $i$, then $M_T$ has maximal rank.
\end{corollary}
\begin{proof}
If $b>0$, Lemma~\ref{count} gives $b\le C(1-\sum_i'w_i)$ with $0<C\le N(T)$. This excludes a positive cokernel in the first case. In the second it gives $b\le N(T)-\sum_i'N(e_i)$ whenever $b>0$, forcing injectivity then.
\end{proof}

\section{Compression and normalized growth}\label{coupling}

Write $\mc_j$ for the degree-$j$ monomials, identified with their exponent vectors. Choose any monomial order. A basis of a subspace can be put in echelon form, giving distinct leading monomials. For any list of subspaces with leading sets $A_1,\ldots,A_l$, their product has dimension at least $|A_1+\cdots+A_l|$. Indeed a product realizes each leading exponent in the sumset, and products selected with distinct leading terms are independent. This is the leading-term step of \cite[Appendix~A]{V4} and \cite[Prop.~4.5]{G}.

\begin{lemma}\label{compress}
In giving lower bounds for the sumset one may assume simultaneously that each $A_i$ is closed under replacing any variable by a variable of smaller index. Equal input sets remain equal and full monomial sets remain full.
\end{lemma}
\begin{proof}
Use the compression argument for integer sumsets, as in \cite[proof of Lemma~2.8]{GT}, along lines of fixed total degree. Choose $a<b$. In each input, fix all exponents other than those of $x_a,x_b$ and replace the set of possible exponents of $x_b$ by the initial interval of the same size starting at zero. Adjust the exponent of $x_a$ accordingly.

For fixed other output exponents, each decomposition into nonempty input fibers of sizes $l_1,\ldots,l_s$ (one from each input) contributed at least $1+\sum_i(l_i-1)$ different sums. Starting at all the minima and moving up one list at a time gives that many strictly increasing values. After compression each contribution is an initial interval of precisely that size. Their union has the largest of these sizes and can be no larger than the original union. Each genuine change decreases the total sum of the variable indices, counted with multiplicity across all inputs. Iteration ends at sets with the asserted closure.
\end{proof}

A monomial of degree $v$ is a sorted word of length $v$ on $1,\ldots,m+1$. Its \emph{cuts} $c_i$ count the letters at most $i$, for $1\le i\le m$. Thus the monomials correspond bijectively to
\[
 \ct_m(v)=\{(c_1,\ldots,c_m)\in\mathbb Z^m:0\le c_1\le\cdots\le c_m\le v\}.
\]
Increasing the cuts weakly decreases each letter of the sorted word, so the compressed sets are upsets under coordinatewise comparison. Their complements are downsets.

For $T=2e+h$, with $e\ge0$ and $h\ge1$, consider the map
\begin{equation}\label{cut}
 P:\ct_m(T)\longrightarrow\ct_m(e),\qquad
 P(c)_i=\min(e,\lfloor c_i/2\rfloor).
\end{equation}
For any $W\subseteq R_e$ compress its leading set into an upset $A$ and let $D=\ct_m(e)\setminus A$. Discard the last $h$ letters of a word of length $T$. The subword in even positions has cuts $P(c)$, and the one in odd positions has cuts at least $P(c)$. Thus $P(c)\in A$ implies that both subwords lie in $A$. Applying Lemma~\ref{compress} to two copies of the leading set and $\mc_h$ gives
\begin{equation}\label{split}
 \codim_{R_T}(W^2 R_h)\le |P^{-1}(D)|,\qquad |D|=\codim_{R_e}W .
\end{equation}
In particular $K_eR_h\subseteq K_{e+h}$, since $R_hR_e=R_{e+h}$. Consequently $K_e^2R_h\subseteq K_e K_{e+h}$, and \eqref{split} bounds the codimension in Lemma~\ref{count}.

\begin{theorem}\label{normalized}
For $m\ge1$, $e\ge0$ and $h\ge1$, the inequality
\[
 \frac{\dim(W^2R_h)}{N(2e+h)}\ge\frac{\dim W}{N(e)}
 \quad\text{for every subspace }W\subseteq R_e
\]
holds if and only if
\begin{equation}\label{scalar}
 e(m+1-2h)\le h(h-1).
\end{equation}
When \eqref{scalar} holds, every downset $D\subseteq\ct_m(e)$ satisfies
\begin{equation}\label{norm}
 |P^{-1}(D)|\le \frac{N(2e+h)}{N(e)}|D|.
\end{equation}
\end{theorem}

\begin{proof}
Define, for fixed $h$,
\[
 \Rat_s(v)=N_s(2v+h)/N_s(v).
\]
For $s,v\ge1$ cancellation gives
\begin{equation}\label{step}
 \Rat_s(v)\le\Rat_s(v-1)
 \quad\Longleftrightarrow\quad v(s+1-2h)\le h(h-1).
\end{equation}
Indeed for $L=2v+h$ the ratio is $v(L+s)(L+s-1)/((v+s)L(L-1))$. For $e>0$ the subspace $x_1R_{e-1}$ has square times $R_h$ equal to $x_1^2R_{2e+h-2}$, so the proposed dimension inequality implies \eqref{step} at $s=m,v=e$.

Conversely \eqref{scalar} implies the same test for all smaller dimensions and degrees. We couple a uniform $c\in\ct_m(T)$ and a uniform $u\in\ct_m(e)$ so that $P(c)\ge u$. We use that a uniform weakly increasing tuple of fixed length $l$ in $[a,b]$ increases stochastically as $a$ increases. Adding $0,\ldots,l-1$ to the entries turns it into a uniform $l$-subset of $[a,b+l-1]$. Assign independent continuous random priorities and select the $l$ smallest priorities. Removing the smallest available integer can only increase the sorted selection.

Induct on $m$, with $m=0$ or $e=0$ trivial. For $1\le j\le e$, \eqref{step} gives
\[
 \PP(P(c)_1\ge j)=\frac{N(T-2j)}{N(T)}
 \ge\frac{N(e-j)}{N(e)}=\PP(u_1\ge j)
\]
since $\Rat_m(e-j)\ge\Rat_m(e)$. Couple the first entries by a common uniform quantile. Given $P(c)_1=j\ge u_1=i$, draw $c_1$ according to its conditional law given $j$. If $j=e$, all projected entries are maximal. Otherwise the remaining source entries are uniform on weak tuples in $[c_1,T]$, and dominate those in $[2j,T]$. Subtracting $2j$ reduces the latter problem to $(m-1,e-j,h)$. By induction and addition of $j$ after projection, the remaining projected entries dominate uniform weak tuples in $[j,e]$, hence those in $[i,e]$ as required. The couplings compose by conditioning on the shared tuple. Now $P(c)\in D$ implies $u\in D$, proving \eqref{norm}. Apply \eqref{split} to finish.
\end{proof}

In particular $\lceil n/2\rceil$ is the least $h$ for which the normalized estimate for squares holds for all $e$. For the full series at the critical count we need a bound even when \eqref{scalar} fails.

\subsection{An exact criterion for higher powers}\label{powers}

The normalized comparison extends to any number of factors. For $q>2$ the analogous test is no longer linear in $e$. The issue is to pass from a single comparison of binomial ratios to all comparisons needed for the conditional distributions. We give this extension here because it also explains the sharpness of the coefficient of $e$ in \eqref{scalar}.

\begin{theorem}\label{qpowers}
Let $m,e\ge1$, $q\ge2$, $h\ge0$ be integers and put $T=qe+h$. The following assertions are equivalent.
\begin{enumerate}
\item For every subspace $W\subseteq R_e$,
\[
 \frac{\dim(W^qR_h)}{N(T)}\ge\frac{\dim W}{N(e)}.
\]
\item The inequality holds for $W=x_1R_{e-1}$.
\item The scalar inequality
\begin{equation}\label{qtest}
 \frac{N(T-q)}{N(T)}\ge \frac{N(e-1)}{N(e)}
\end{equation}
holds.
\end{enumerate}
The least $h$ working simultaneously for every $e\ge1$ is
$\lceil(q-1)(m+1)/2\rceil$. Here $W^q$ denotes the span of products of $q$ elements of $W$, with the factors allowed to differ.
\end{theorem}

\begin{proof}
The first implication is immediate, and the second assertion is \eqref{qtest} since $W^qR_h=x_1^qR_{T-q}$ for that principal test space. Put $t=qe$. By cancelling factorials, \eqref{qtest} means
\begin{equation}\label{qprod}
 \prod_{i=0}^{q-1}\left(1+\frac{m}{t+h-i}\right)\le 1+\frac{qm}{t}.
\end{equation}
If this holds for $m$, it holds for any smaller positive dimension parameter. Subtract one and divide by $m$ to obtain a polynomial in $m$ on the left with nonnegative coefficients.

\smallskip
\noindent\emph{Persistence in $e$.}
First we can assume $h\ge q-1$. Indeed at $h=q-1$ the left side is
$\prod_{j=0}^{m-1}(1+q/(t+j))$ by cancellation. This is at least $1+qm/t$ by induction on $m$, because
\[
 (1+qj/t)(1+q/(t+j))-(1+q(j+1)/t)
 =\frac{q(q-1)j}{t(t+j)}\ge0.
\]
Any smaller $h$ makes the left side strictly larger.

Set $L=qm$ and introduce the signed density
\[
 g(x)=\mathbf1_{[0,L]}(x)-\sum_{i=0}^{q-1}\mathbf1_{[h-i,h-i+m]}(x),
 \qquad G(x)=\int_0^x g(y)\,dy .
\]
Both unsigned masses are $L$. The subtracted intervals cover their joint span without gaps, since $m\ge1$. Hence $G$ first increases weakly, then decreases weakly over that span, and finally increases weakly to zero if the span ends before $L$. If the span ends at or beyond $L$, the final part is constant. In particular $G$ has at most one change of sign, from positive to negative.

Taking logarithms of \eqref{qprod} and integrating by parts gives exactly
\[
 \int_0^\infty\frac{g(x)}{t+x}\,dx
 =\int_0^\infty\frac{G(x)}{(t+x)^2}\,dx\ge0.
\]
There are no boundary terms. If $0<t'<t$, then $(t+x)^2/(t'+x)^2$ decreases in $x$. In the case of a sign change at $x_0$, the integral for $t'$ is at least the integral for $t$ multiplied by $(t+x_0)^2/(t'+x_0)^2$. The constant-sign cases are immediate. Thus whenever the test holds, it persists for each smaller positive $e$.

\smallskip
\noindent\emph{Coupling.}
Replace $P(c)_i$ by $\min(e,\lfloor c_i/q\rfloor)$. For $1\le j\le e$, multiply \eqref{qtest} at $e,e-1,\ldots,e-j+1$ to get
\[
 \frac{N(T-qj)}{N(T)}\ge\frac{N(e-j)}{N(e)}.
\]
The first projected cut therefore dominates the first uniform degree-$e$ cut. Conditional on the first projected cut being $j<e$, the actual cut is at least $qj$, so the remaining source cuts dominate a uniform weak tuple in $[qj,T]$. Subtracting $qj$ gives parameters $(m-1,e-j,h)$ where the same test is available, unless the length is zero. Restoring $j$ after projection and using the ordered first cuts gives the conditional coupling of Theorem~\ref{normalized}. At $j=e$ the remaining projected cuts are maximal. Induction thus couples the entire projected vector above a uniform degree-$e$ vector.

Compress $q$ copies of the leading set of $W$ simultaneously. Discard the last $h$ letters of the long sorted word and assign the others cyclically to $q$ words. Each of their cuts is at least the corresponding projected cut. Whenever the coupled degree-$e$ word belongs to the compressed upset, all $q$ words belong to it. This event has probability $\dim W/N(e)$, proving the desired growth by leading terms.

\smallskip
\noindent\emph{Uniformity in $e$.}
Multiplying the integral of $G(x)/(t+x)^2$ by $t^2$ and letting $e$ tend to infinity yields, by compact support,
\[
 \int_0^\infty G(x)\,dx=-\int_0^\infty xg(x)\,dx
 =L\left(h-\frac{(q-1)(m+1)}{2}\right).
\]
Indeed the mean centers of the subtracted intervals and of $[0,L]$ are $h-(q-1)/2+m/2$ and $L/2$, respectively. If the answer is negative the test eventually fails. If it is nonnegative, the decreasing weight $(t+x)^{-2}$ preserves nonnegativity by the same sign comparison. Since the proposed threshold is at least $q-1$, this completes the proof.
\end{proof}

\begin{example}
Take $m=3$ and $q=3$. The uniform value is $h=4$. At $h=3$ already $e=1$ fails because $N(3)/N(6)=20/84<1/4$. At $h=4$ the theorem applies in every degree and over every field, including characteristic three. The distinction between products and cubes matters in this characteristic. For $W=R_1$, the linear span of individual cubes is generated by just $x_1^3,\ldots,x_4^3$. Its multiples of degree $7$ miss $x_1^2x_2^2x_3^2x_4$, whereas $W^3R_4=R_7$.
\end{example}

\section{The bound beyond normalized growth}\label{tails}

\begin{theorem}\label{fibers}
For all $m,e\ge0$, $h\ge1$ and every downset $D\subseteq\ct_m(e)$,
\begin{equation}\label{fiberbound}
 |P^{-1}(D)|\le \max\{2^m,\Rat_m(e)\}|D|.
\end{equation}
\end{theorem}

The difficulty is that the individual fibers can exceed $2^m$. A coordinate at the cap $e$ has $h+1$ possible lifts. Instead of bounding these fibers separately, we sort the targets by the number of initial zeros. A downset occupies an increasing fraction of these sections as the number of zeros grows. We therefore need bounds for averages over \emph{upper tails} of this number.

\subsection{Means over upper tails}

For $1\le j\le m$ and $v\ge1$, let $W_j(v)$ be the mean fiber size on targets in $\ct_m(v)$ with at least $j$ zeros, using \eqref{cut} with target degree $v$. Write $s=m-j$ and $L=2v+h$. The first $j$ source cuts lie in $\{0,1\}$. If all are zero, the remaining $s$ entries are unrestricted. In the other $j$ cases the remainder starts at one or higher. Thus
\begin{equation}\label{tail}
 W_j(v)=\frac{N_s(L)+jN_s(L-1)}{N_s(v)}
       =\left(1+\frac{jL}{L+s}\right)\Rat_s(v).
\end{equation}

\begin{lemma}\label{means}
Suppose $h\ge2$ and $e(m+1-2h)>h(h-1)$. Then $W_1(e)\le2^m$. If also $m\ge3h$, then $W_j(e)\le2^m$ for $j=2,3$.
\end{lemma}
\begin{proof}
We show that the indicated means are increasing for $v\ge e$. Their limits are $(j+1)2^{m-j}\le2^m$. Write
\[
 Y=v(m+1-2h)-h(h-1)>0,\qquad A=(j+1)L+s.
\]
From \eqref{tail},
\[
 \frac{W_j(v+1)}{W_j(v)}
 =\frac{(A+2(j+1))(L+s+1)(L+s)(v+1)}
        {A(L+1)(L+2)(v+s+1)} .
\]
Subtract the denominator from the numerator and divide by $s>0$. Expanding with $s=m-j$ and $L=2v+h$ gives
\begin{align}
 &(A+2(j+1))Y+E_j,\label{taildiff}\\
 E_j&=(m+1-j)(m+j+(j-1)h)\notag\\
 &\hspace{10mm}{}+jv\big(m-(j-1)h-3j+4-2(j-1)v\big).\notag
\end{align}
Here $m\ge2h$ by the strict hypothesis. For $j=1$, $E_1=(m+1)(m+v)>0$.

For $j=2,3$ use $m\ge3h$. If $v\le h-1$, the second term in $E_2$ is at least $2v(2h-2-2v)\ge0$, and
\[
 E_3\ge (3h-2)(5h+3)-3(h-1)(3h+1)=6h^2+5h-3>0.
\]
Indeed $h-5-4v\ge-3h-1$ in this range. If $v\ge h$, then $Y\ge v(h+1)-h(h-1)\ge2v$. We have $E_2\ge-4v^2$ and $E_3\ge-3v(5+4v)$. In each case the positive term in \eqref{taildiff} is at least $2v(j+1)(2v+h+2)$, which dominates the stated loss. This proves the lemma.
\end{proof}

\subsection{Exact multiplicities and the induction}

\begin{proof}[Proof of Theorem~\ref{fibers}]
Induct on $m+e$. Empty tuples and $e=0$ are immediate. If $h=1$ each cut has at most two lifts. If \eqref{scalar} holds, apply Theorem~\ref{normalized}. We may therefore assume $m,e\ge1$, $h\ge2$ and
\begin{equation}\label{failure}
 e(m+1-2h)>h(h-1).
\end{equation}
By \eqref{step}, $\Rat_m(e-1)<\Rat_m(e)$ and all further steps increase strictly to $2^m$. In particular both displayed values are below $2^m$.

For targets with no zero, subtract one from every target cut and two from every source cut. The resulting section of $D$ is a downset in $\ct_m(e-1)$, so induction gives the desired bound there. For $1\le t\le m$ let
\[
 w_t=N_{m-t}(e-1),\qquad
 a_t=(t+1)\Rat_{m-t}(e-1).
\]
These are the number of targets with exactly $t$ zeros and their mean fiber size, respectively. The initial zeros lift to a weak string of zeros and ones in $t+1$ ways. The remaining cuts reduce as before after dropping the initial zeros. Induction on this residual downset bounds the mean on any nonempty section of $D$ with exactly $t$ zeros by
\begin{equation}\label{bt}
 b_t=\max\{(t+1)2^{m-t},a_t\}.
\end{equation}

Let $\theta_t$ be the fraction of the $w_t$ targets lying in $D$. Then $\theta_t\le\theta_{t+1}$ for $t<m$. To see this, delete a uniformly chosen occurrence from a uniform weak tuple of length $m-t$ in $[1,e]$. The shorter tuple is uniform, since for each output with multiplicities $r_i$ the total incoming multiplicity is $\sum_{i=1}^e(r_i+1)=m-t-1+e$. Replacing the deleted occurrence by an initial zero lowers the original tuple. Downward closure gives the assertion.

It suffices to show, for every $1\le j\le m$,
\begin{equation}\label{tailsum}
 \sum_{t=j}^m w_t(b_t-2^m)\le0 .
\end{equation}
Indeed $\theta_t$ is a nonnegative combination of the indicators $\mathbf1_{t\ge j}$, with coefficients $\theta_1,\theta_2-\theta_1,\ldots,\theta_m-\theta_{m-1}$. Multiplying by these coefficients and adding proves the bound on all sections with zeros.

Suppose some tail in \eqref{tailsum} has positive sum. Remove initial terms with $b_t\le2^m$ until the first remaining index $l$ has $b_l>2^m$. Since $(l+1)2^{m-l}\le2^m$, we have $a_l>2^m$ and $\Rat_{m-l}(e-1)>2^{m-l}$. The successive factors of $\Rat_s(e-1)/2^s$ as $s$ increases from zero are
\[
 \frac{2e-2+h+s}{2e-2+2s},\qquad s=1,2,\ldots .
\]
They are at least one until $s=h$ and at most one thereafter. The sequence starts at one, so it is at least one throughout $0\le s\le m-l$. Consequently $b_t=a_t$ for every $t\ge l$. We have produced a tail of the $a_t$ with mean greater than $2^m$.

Let $p$ be the first maximum of $a_1,\ldots,a_m$. The sequence is unimodal. Indeed for $t>1$, putting $s=m-t$, we have
\begin{equation}\label{peak}
 a_t>a_{t-1}\ \Longleftrightarrow\
 (t+1)(e+s)>t(2e+h+s-1)\
 \Longleftrightarrow\ s\ge(t-1)(e-1)+th .
\end{equation}
The last equivalence uses integrality. If $l>p$, adjoining the terms from $p$ through $l-1$ cannot decrease the mean. In either case there exists $j\le p$ with
\[
 W_j(e)=\frac{\sum_{t=j}^m w_t a_t}{\sum_{t=j}^m w_t}>2^m .
\]

We finally locate $p$. If $p\ge4$ then $s=m-p\ge4h$ by \eqref{peak}. For such $s$ one has $\Rat_s(v)\le2^s$ for all $v\ge0$. In fact \eqref{step} shows that the maximum is bounded by the larger of the initial value and the limit. The initial value divided by $2^s$ decreases for $s\ge4h$, and the binomial theorem applied to $(1/5+4/5)^{5h}$ gives
\[
 \binom{5h}{h}\le (5^5/4^4)^h\le 2^{4h}.
\]
Thus $a_p\le(p+1)2^{m-p}\le2^m$, a contradiction. Hence $p\le3$. If $p\ge2$, the rise at $t=2$ implies $e\le m-2h$ by \eqref{peak}. Together with \eqref{failure} this gives
\[
 (m-2h)(m+1-2h)>h(h-1),
\]
so $m\ge3h$. All possible $j\le p$ are now covered by Lemma~\ref{means}. This contradiction proves \eqref{tailsum} and completes the induction.
\end{proof}

\section{The first zero and lists of mixed degrees}\label{finish}

For $d\le T<2d$ and active $i$ put
\[
 e_i=T-d_i,\qquad h_i=2d_i-T,\qquad T=2e_i+h_i.
\]
Call the test at $i$ successful if $e_i(n-2h_i)\le h_i(h_i-1)$, and set
\begin{equation}\label{weightsdef}
 w_i(T)=
 \begin{cases}
 N(e_i)/N(T)&\text{if the test succeeds},\\
 2^{-m}&\text{otherwise}.
 \end{cases}
\end{equation}
A failure implies $N(T)/N(e_i)<2^m$ by \eqref{step} and the limit of $\Rat_m$. Hence $w_i(T)\le N(e_i)/N(T)$ in both cases.

\begin{proposition}\label{mixed}
At each $d\le T<2d$ the map $M_T$ has maximal rank if all active tests succeed, and is surjective if $\sum_i'w_i(T)\ge1$.
Let $\tau$ be the first $T$ in this range where a degree-$d$ form fails the test, or $2d-1$ if none does. If $\sum_i'w_i(\tau)\ge1$ at that degree, then \eqref{series} holds.
\end{proposition}
\begin{proof}
Apply \eqref{split} with $W=K_{e_i}$. Theorems~\ref{normalized} and \ref{fibers} give the codimension bounds required by Corollary~\ref{weights}. Before $\tau$ all active tests succeed, since increasing the generating degree decreases $e_i$ and increases $h_i$, and a failure requires $n-2h_i>0$. Below $d$ the source is zero. Surjectivity at $\tau$ now gives the series by the coefficient comparison following \eqref{map}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For equal degrees all active tests are identical. Either they succeed and $M_T$ has maximal rank, or they fail and $r2^{-m}\ge1$ gives surjectivity. Thus $M_T$ has maximal rank through $2d-1$. By \eqref{crit}, $T_*$ exists in the stated interval. Every degree below $T_*$ has injective map with positive cokernel, and at $T_*$ the map is surjective, including the case of equal dimensions. These are precisely the coefficients required by \eqref{series}, since the quotient stays zero thereafter. When $d=1$, the argument uses only $T=1$, where $r\ge2^m\ge m+1$ and the general forms span $R_1$.
\end{proof}

\begin{corollary}\label{location}
At $r=2^m$ with $m\ge2$, put $a=\lfloor m/2\rfloor$. Then $2d-T_*$ is nondecreasing as $d$ grows, takes values between $1$ and $a$, and equals $a$ whenever
\begin{equation}\label{loc}
 d\ge a,\qquad (d-a)(m+1-2a)>a(a-1).
\end{equation}
For $m=1$ one has $T_*=2d-1$.
\end{corollary}
\begin{proof}
The last assertion follows from $N(j)=j+1$ for $j\ge0$. Suppose $m\ge2$. For $h\ge a+1$ and $e\ge0$ we have $\Rat_m(e)>2^m$. Indeed decrease $h$ to the real number $c=(m+1)/2$ in the product $\prod_{i=1}^m(2e+h+i)/(e+i)$. Pair factors with indices $i$ and $m+1-i$. The paired numerator at $h=c$ is $4(e+c)^2-(i-c)^2$, whereas four times the paired denominator is $4(e+c)^2-4(i-c)^2$. The middle factor, if present, is two, and there is at least one strict pair.

Now $2d-T_*$ is the largest $1\le h\le d$ with $\Rat_m(d-h)\le2^m$. The preceding comparison bounds it by $a$, and $h=1$ always qualifies. For fixed $h$ the sequence $\Rat_m(v)$ first decreases weakly and then increases weakly to $2^m$, allowing one phase to be absent, by \eqref{step}. Thus each qualifying $h$ continues to qualify. Under \eqref{loc} the test fails at $h=a$, giving $\Rat_m(d-a)<2^m$ as desired.
\end{proof}

This recovers the large-degree location $2d-\lceil n/2\rceil+1$ of \cite[Thm.~A]{G} for $n\ge5$ with an explicit sufficient bound in every characteristic. The first zero can come later for small $d$. For example, for $n=9$, $d=4$ and $r=256$, one has $N(4)=495>256$ and $N(5)=1287<256\cdot9$, so $T_*=5$ while $2d-a=4$.

\begin{example}
For fifteen sextics and two septics in five variables, the tests succeed through degree $9$, with
\[
 \dim A_9=715-15\cdot35-2\cdot15=160.
\]
At $\tau=10$ the weights sum to $15/16+70/1001>1$. Thus $10$ is the first zero and the mixed series follows. The number of forms of least degree is below $2^4$.
\end{example}

\section{Two splittings of a random monomial}\label{random}

The inclusion $K_eR_h\subseteq K_{e+h}$ used above forgets that the complementary kernels have equal codimensions. Retaining this equality gives another estimate, useful when $d$ and $n$ grow together. All probabilities below concern finite monomial counts or auxiliary real random variables.

\begin{lemma}\label{urnlemma}
Let $0\le e<D$, $T=e+D$, and let $U\subseteq R_e$, $V\subseteq R_D$ have the same codimension $q$. Set
\[
 p=\frac{q}{N(e)},\qquad x=\frac{N(e)}{N(D)},\qquad
 \rho=\frac{e}{e+n}.
\]
Then
\begin{equation}\label{urne}
 \frac{\codim_{R_T}(UV)}{N(T)}
 \le p+\min\{x,2x+\rho-1\}\,p(1-p).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{compress} it suffices to lower-bound the sumset of two compressed exponent sets $A,B$ of densities $\alpha=1-p$, $\beta=1-xp$ in their respective degrees.

\smallskip
\noindent\emph{A random exponent vector.}
Order $n-1$ independent uniform points in $[0,1]$ and let $P_1,\ldots,P_n$ be the successive spacings, including the endpoints. Their vector is uniform on the simplex, since the joint density of the ordered points is $(n-1)!$ and the change to the first $n-1$ spacings has determinant one. Given $P$, draw independent labels with these probabilities. For $l$ draws the count vector is uniform among the degree-$l$ exponents. Indeed, for $\sum u_i=l$,
\[
 \frac{l!}{\prod_i u_i!}\EE\prod_i P_i^{u_i}
 =\frac{l!(n-1)!}{(l+n-1)!}=\frac1{N(l)}.
\]
The integral follows by integrating successive coordinates of the simplex, rescaling the remaining simplex at each step and using
$\int_0^1 t^a(1-t)^b\,dt=a!b!/(a+b+1)!$ by integration by parts.

Let $X,Y,Z$ be the count vectors of disjoint blocks of $e,e,D-e$ draws. In particular $X+Y+Z$ is uniform in degree $T$. We claim
\begin{equation}\label{association}
 \PP(X\in A,\ Y+Z\in B)\ge\alpha\beta .
\end{equation}
The two events are conditionally independent given the spacings. Both conditional probabilities increase weakly in each of the original independent points. Indeed increasing a point increases the ordered cuts weakly. Sampling labels from the resulting intervals with the same uniforms therefore decreases the labels weakly, preserving membership in the compressed sets. Increasing functions of independent variables have nonnegative covariance by the product-measure correlation inequality of Harris type \cite{H}. For one variable the covariance is half the expected product of the differences at two independent copies. Conditioning on the last variable gives the general assertion by induction, since the two conditional means are themselves increasing. This proves \eqref{association}.

\smallskip
\noindent\emph{Controlling the overlap.}
For the two equal blocks we have
\begin{equation}\label{overlap}
 \PP(X\in A,\ Y\in A)\le \alpha^2+\rho\alpha(1-\alpha).
\end{equation}
We include the spectral calculation for the Dirichlet--multinomial chain \cite[Prop.~4.12]{KZ}. On real functions of degree-$e$ count vectors define $Kf(u)=\EE[f(Y)\mid X=u]$. The joint law is symmetric, so $K$ is self-adjoint for the uniform measure. Write $(a)_{\underline j}$ and $(a)_{\overline j}$ for falling and rising factorials, both one at $j=0$. For a nonnegative integer vector $b$ of sum $j\le e$, put $f_b(u)=\prod_i (u_i)_{\underline{b_i}}$. Then
\[
 Kf_b(u)=\frac{(e)_{\underline j}}{(e+n)_{\overline j}}
             \prod_i(u_i+1)_{\overline{b_i}}.
\]
Indeed conditional on $P$, counting ordered choices of distinct draw positions gives the factor $(e)_{\underline j}\prod_iP_i^{b_i}$. Conditioning on $X=u$ weights the uniform simplex density by a multiple of $\prod_i P_i^{u_i}$. The ratio of the preceding simplex integrals gives the formula.

The functions $f_b$ with $|b|\le j$ span the restrictions of polynomials of degree at most $j$ by their leading terms. Thus $K$ preserves each such space and acts modulo the preceding space by the scalar $(e)_{\underline j}/(e+n)_{\overline j}$. By self-adjointness the same holds on each successive orthogonal difference. At $j=e$ the functions include multiples of all point indicators. All nonconstant eigenvalues are therefore at most $\rho$, and applying the resulting quadratic form bound to $\mathbf1_A-\alpha$ proves \eqref{overlap}. For $e=0$ there are only constants.

\smallskip
\noindent\emph{The union of the two events.}
Either of the events
\[
 \{X\in A,\ Y+Z\in B\},\qquad
 \{Y\in A,\ X+Z\in B\}
\]
places the total in $A+B$. Both have probability at least $\alpha\beta$, and their intersection requires $X,Y\in A$. The density of $A+B$ is consequently at least
\[
 \max\{\alpha\beta,2\alpha\beta-\alpha^2-\rho\alpha(1-\alpha)\}
 =1-p-\min\{x,2x+\rho-1\}p(1-p).
\]
This proves \eqref{urne}.
\end{proof}

\begin{theorem}\label{combined}
For $d\le T<2d$ and each active $i$, let $w_i=w_i(T)$ be as in \eqref{weightsdef}. Put
\[
 x_i=\frac{N(e_i)}{N(d_i)},\quad \rho_i=\frac{e_i}{e_i+n},\quad
 \delta_i=\begin{cases}
 0 &\text{if the test in \eqref{weightsdef} succeeds},\\
 \max\{0,\min\{x_i,2x_i+\rho_i-1\}\}&\text{otherwise}.
 \end{cases}
\]
For the general map $M_T$ we have
\begin{align}
 \sum_i'\frac{N(e_i)}{1-\delta_i}&\le N(T)
       &&\Longrightarrow\quad\text{injective},\label{inject}\\
 \sum_i'\max\left\{w_i,\frac{N(e_i)}{(1+\delta_i)N(T)}\right\}&\ge1
       &&\Longrightarrow\quad\text{surjective}.\label{surject}
\end{align}
\end{theorem}
\begin{proof}
Suppose the generic cokernel dimension $b$ is positive. With the notation of Lemma~\ref{count}, set $c=C/N(T)$ and $p_i=k_{e_i}/N(e_i)$. The complementary kernels have equal codimension. By Lemma~\ref{urnlemma}, or Theorem~\ref{normalized} and \eqref{split} when the test succeeds,
\[
 c\le p_i+\delta_i p_i(1-p_i).
\]
Since $0\le\delta_i\le x_i<1$ we have $c\le(1+\delta_i)p_i$ and $1-c\ge(1-\delta_i)(1-p_i)$. Also $k_{e_i}\ge C w_i$ by the proof of Proposition~\ref{mixed}. Thus the hypothesis of \eqref{surject} gives $\sum_i' k_{e_i}\ge C$, contradicting \eqref{ineq}.

Under the hypothesis of \eqref{inject} we get
\[
 \sum_i'(N(e_i)-k_{e_i})
 \le (1-c)\sum_i'\frac{N(e_i)}{1-\delta_i}\le N(T)-C .
\]
Substitution in \eqref{ineq} gives $b\le N(T)-\sum_i'N(e_i)$ as required. If $b=0$ the source dimension under \eqref{inject} is at most the target dimension, so surjectivity implies injectivity there as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{urnintro}]
At $T\le2d-h$ every active $e_i$ is at most $d-h$, and $d_i\ge d$. Hence \eqref{urntest} implies
\[
 2x_i+\rho_i\le\frac{n}{d-h+n}+\frac{d-h}{d-h+n}=1 .
\]
All $\delta_i$ are zero, so comparison of the two dimensions gives one of \eqref{inject} and \eqref{surject}. At $h=1$ the left side of \eqref{urntest} is $d/(d+n-1)$, giving exactly $2d\le n$. The series claim follows from surjectivity before $2d$.
\end{proof}

\begin{example}\label{both}
Take twelve forms of degree $18$ and $243$ of degree $19$ in nine variables. The two estimates in \eqref{surject} are both needed to reach degree $34$ by this test. Through degree $31$ all scalar tests succeed. At $T=32,33$ the left side of \eqref{inject} divided by $N(T)$ is respectively
\[
 \frac{1347204}{1941797},\qquad \frac{34319274}{38317903}.
\]
Both are below one. In particular $\dim A_{33}=95548245-12\cdot490314-243\cdot319770=11960367$.
At $T=34$ the two degrees give the entries in this table.
\begin{center}
\begin{tabular}{@{}crccc@{}}
\toprule
$d_i$ & $N(e_i)$ & $\delta_i$ & $w_i$ & $N(e_i)/((1+\delta_i)N(34))$\\
\midrule
$18$ & $735471$ & $153/325$ & $1/256$ & $21505/5075882$\\
$19$ & $490314$ & $1561/23400$ & $1/256$ & $1032240/265060859$\\
\bottomrule
\end{tabular}
\end{center}
Using either one of the last two columns alone gives a sum below one. Taking the better bound for each degree gives
\[
 12\cdot\frac{21505}{5075882}+\frac{243}{256}
 =\frac{649751343}{649712896}>1.
\]
Thus $34$ is the first zero and \eqref{series} holds.
\end{example}

\subsection{Consequences for the number of generators}

For equal degrees write $T=d+e$ with $0\le e<d$ and let $\delta$ be the common value of $\delta_i$. Theorem~\ref{combined} confines any exception to maximal rank to the open interval centered at $N(T)/N(e)$ of half-width
\[
 \delta\,\frac{N(T)}{N(e)}\le\frac{N(T)}{N(d)}\le N(e).
\]
The last inequality follows by factoring each monomial. Compare Nenashev \cite{N}, whose half-width is $N(e)$ in characteristic zero for a broader class of generating families. Here the interval can be empty in every characteristic.

For example, when $d=n-1=m\ge2$, take $h=2$ in Theorem~\ref{urnintro}. The two sides of \eqref{urntest} are $(m-1)/(2(2m-1))$ and $(m+1)/(2(2m-1))$. A sufficient count for the full series is therefore
\[
 r\ge \frac{\binom{3m-2}{m}}{\binom{2m-2}{m}}
 \sim \frac{8\sqrt3}{9}\left(\frac{27}{16}\right)^m .
\]
Here the ratio of the shifted binomials to $\binom{3m}{m}/\binom{2m}{m}$ tends to $16/9$, and Stirling's formula supplies the factor $\sqrt3/2$.

\begin{corollary}\label{asym}
Suppose $m\to\infty$ and $d/m\to\kappa\in(0,\infty)$. Set
\[
 h=\min\left\{d,\left\lceil
 \frac{\log(2(d+n)/n)}{\log(1+(n-1)/d)}
 \right\rceil\right\},
 \qquad r_0=\left\lceil\frac{N(2d-h)}{N(d-h)}\right\rceil .
\]
Then $h$ remains bounded, and $r\ge r_0$ suffices for the full series in common degree $d$. With $\Phi(t)=(1+t)\log(1+t)-t\log t$ one has
\[
 \lim_{m\to\infty}\frac{\log r_0}{m}
 =\Phi(2\kappa)-\Phi(\kappa)<\log 2 .
\]
Moreover $r_0$ is within a bounded factor of the smallest count that can give vanishing before degree $2d$.
\end{corollary}
\begin{proof}
Successive ratios give $N(d-h)/N(d)\le(d/(d+n-1))^h$. The logarithmic choice of $h$ makes the latter at most $n/(2(d+n))$, which suffices in \eqref{urntest}. At the cap $h=d$, use $N(d)\ge2$ directly. The series follows from Theorem~\ref{urnintro}.

The expression defining $h$ is bounded in the indicated limit. Stirling's formula gives $\log N(j)/m\to\Phi(t)$ if $j/m\to t>0$, proving the limit since rounding costs at most $\log 2$ in the logarithm. The difference $\Phi(2t)-\Phi(t)$ has derivative $\log((1+1/(2t))^2/(1+1/t))>0$ and tends to $\log 2$ as $t\to\infty$. Finally \eqref{crit} gives a necessary count $N(2d-1)/N(d-1)$ for vanishing by $2d-1$. Shifting both arguments by $1-h$ costs only boundedly many factors of $N(j)/N(j-1)=(j+m)/j$ or their reciprocals, all bounded in this regime.
\end{proof}

The last comparison concerns the onset of vanishing. For a count below the dimension threshold in \eqref{crit}, the conjectural quotient can still be nonzero at $2d-1$. Its further coefficients involve relations among the generators, and the preceding rank criteria alone do not determine them.

\section{Injectivity below the critical count}\label{subcritical}

There is a different use for the product of complementary kernels. To get surjectivity we bounded its codimension from above by a multiple of the common rank. To get injectivity we can bound its dimension from below by a multiple of the dimension of the smaller kernel. This section gives such a bound uniform in the two degrees, with explicit control of its dependence on $m$.

\subsection{An injectivity criterion}

Use $m\ge2$. Fix a target $d\le T<2d$. For each active index choose $L_i>0$ such that for all nonzero functionals over all extension fields
\begin{equation}\label{lowerL}
 \dim(K_{e_i}K_{d_i})\ge L_i\big(N(e_i)-k_{e_i}\big),
 \qquad L_i N(e_i)\le N(T).
\end{equation}
One can always take $L_i=1$, since $N(d_i)>N(e_i)$ ensures that $K_{d_i}$ contains a nonzero element, and multiplication by that element is injective on $K_{e_i}$.

\begin{lemma}\label{Lcriterion}
Under \eqref{lowerL}, if $\sum_i'1/L_i\le1$ then $M_T$ is generically injective, as are all the maps in smaller target degrees.
\end{lemma}

\begin{proof}
The source dimension is at most $N(T)$ by the second part of \eqref{lowerL}. If the generic cokernel has positive dimension $b$, use $C$ from Lemma~\ref{count}. Then
\[
 \sum_i'\big(N(e_i)-k_{e_i}\big)
 \le (N(T)-C)\sum_i'\frac1{L_i}\le N(T)-C .
\]
Substitution in \eqref{ineq} gives $b\le N(T)-\sum_i'N(e_i)$. If $b=0$, the dimension comparison suffices. Finally a nonzero relation in any earlier degree would give a nonzero relation at $T$ by multiplying by a monomial.
\end{proof}

For example Theorem~\ref{combined} allows $L_i=(1-\delta_i)N(T)/N(e_i)$. Indeed Lemma~\ref{urnlemma} gives product density at least $(1-p_i)(1-\delta_i p_i)$ for the complementary kernels when the scalar test fails, and the successful case uses Theorem~\ref{normalized}. We now obtain another choice particularly suited to $d$ large compared with $m$.

\begin{theorem}\label{productL}
Let $0\le e<D$, and let $U\subseteq R_e$, $V\subseteq R_D$ have the same codimension. For a real number $L\ge m-1$, suppose
\begin{equation}\label{loss}
 \delta=\min\left\{\frac{16m(m-1)}{D},
                 \frac{2L(m-1)^2}{D+m-1}\right\}
 \ \le\ \min\left\{\frac12,\,1-\frac{L^2}{4^m}\right\}.
\end{equation}
Then $\dim UV\ge L\dim U$.
\end{theorem}

Taking $U=R_e$ and $V=R_D$ also gives $L N(e)\le N(D+e)$, so Theorem~\ref{productL} provides both parts of \eqref{lowerL}. Its two alternative losses serve different purposes. The first is independent of $L$ and allows $L$ to be only one unit below $2^m$. The second can be smaller for moderate $L$.

\subsection{An estimate for sums away from the faces}

We shall use a simple consequence of Brunn--Minkowski. For completeness we give the box argument using the Hadwiger--Ohmann cut as in Gardner \cite[proof of Thm.~4.1]{Gardner}. Only the geometric-mean version is needed.

\begin{lemma}\label{boxes}
Let $C\subseteq\mathbb Z_{\ge0}^l$ be a finite coordinatewise downset, $l\ge1$. Suppose $X,Y$ are finite sets of integer vectors, $X+Y\subseteq C$, and every vector of $X+Y$ has all its coordinates strictly positive. Then
\[
 |C|\ge2^l\sqrt{|X|\,|Y|}.
\]
\end{lemma}

\begin{proof}
For finite unions $E,F$ of axis-parallel closed boxes with disjoint interiors in each union we claim
\[
 \operatorname{vol}(E+F)\ge2^l
             \sqrt{\operatorname{vol}(E)\operatorname{vol}(F)}.
\]
Zero volumes are trivial. For two single boxes this follows by taking the product of the inequalities $a+b\ge2\sqrt{ab}$ for the pairs of side lengths. Otherwise choose two positive-volume boxes from a union with at least two such boxes, say $E$. A coordinate hyperplane separates their interiors after a translation, dividing $E$ in proportions $\theta,1-\theta$ with $0<\theta<1$. Each half uses strictly fewer positive-volume boxes than $E$. Cut $F$ perpendicular to the same axis in the same volume proportions, possible by continuity of volume under the moving cut. Translate both cuts to coordinate zero. Each half of $F$ has at most its original number of boxes. By induction on the total number of boxes, add the bounds for the sums of the two lower halves and of the two upper halves. The sums overlap only on the cutting plane, up to null sets, and the two bounds are the desired one multiplied by $\theta$ and $1-\theta$. Degenerate pieces may always be omitted for a lower bound.

Apply the claim to $E=X+[0,1]^l$ and $F=Y+[-1,0]^l$. Their volumes are $|X|$ and $|Y|$. If $v\in X+Y$ then $v-\varepsilon\in C$ for each $\varepsilon\in\{0,1\}^l$ by positivity and downward closure. Hence $v+[-1,1]^l\subseteq C+[0,1]^l$. The latter set has volume $|C|$.
\end{proof}

\subsection{Two ways of removing faces}

\begin{proof}[Proof of Theorem~\ref{productL}]
For this proof index the variables from $0$ to $m$. Compress the two leading sets simultaneously by Lemma~\ref{compress} and then drop the exponent of $x_0$. In each degree this projection is injective and it commutes with addition across degrees. The resulting sets $A,B$ are downsets in $\mathbb Z_{\ge0}^m$, since a lost unit goes to $x_0$. They are also closed under moving units from any coordinate to an earlier one. Let
\[
 a=|A|,\quad C=A+B,\quad P=N_{m-1}(D),\quad Q=N_{m-2}(D).
\]
The set $C$ is a downset by splitting a decrease between the two summands. Equal codimensions and $D>e$ give
\begin{equation}\label{surplus}
 |B|=a+N(D)-N(e)\ge a+P,\qquad
 \frac{Q}{P}=\frac{m-1}{D+m-1}.
\end{equation}
This surplus of at least one full face is essential to the argument.

Assume $a>0$ and $|C|<La$. By \eqref{loss}, $L<2^m$. Write $s$ for the number of points of $B$ with last coordinate zero. We have $s\le P$. We shall select $A'\subseteq A$ and $B'\subseteq B$ with all sums positive in every coordinate and
\begin{equation}\label{enoughfaces}
 |A'|\,|B'|\ge (1-\delta)a^2 .
\end{equation}
If $s$ is large we discard the last face of $B$ and the remaining faces of $A$. If $s$ is small we can afford to discard all faces of $B$. For each strategy we give the two estimates corresponding to \eqref{loss}, using only the smaller loss in any given application.

\smallskip
\noindent\emph{First loss, large last face.}
Suppose $\delta=16m(m-1)/D$ and $s\ge P/2$. Here and in the next case $D\ge32m(m-1)$. Keep in $B'$ all points with positive last coordinate, so $|B'|\ge a$. Fix $1\le j<m$ and write $q_i$ for the number of points of $A$ with last coordinate $i$ and $j$th coordinate zero. Write $b_t$ for the number of points in the last zero face of $B$ with $j$th coordinate $t$ and with the other $m-2$ coordinates positive. Then
\[
 q_i,b_t\le Q,\qquad
 \sum_t b_t\ge s-(m-2)Q\ge P/4.
\]
Indeed each of the $m-2$ faces excluded inside the last zero face costs at most $Q$ points, and $Q/P\le(m-1)/D$.

In the slice of $C$ with last coordinate $i$ and $j$th coordinate $t$, apply Lemma~\ref{boxes} in the remaining $m-2$ coordinates. The slice is a downset in these coordinates, and the $B$ terms ensure positivity. The slice has size at least
\[
 2^{m-2}\sqrt{q_i b_t}\ge 2^{m-2}q_i b_t/Q .
\]
For $m=2$ the two counts are zero or one and the bound is immediate. Summing over disjoint slices $(i,t)$ and using $|C|<2^m a$ gives $\sum_i q_i\le16Qa/P$. Remove the $m-1$ coordinate faces so estimated from $A$. The remaining $A'$ has size at least
\[
 a\big(1-16(m-1)Q/P\big)\ge (1-\delta)a.
\]

\smallskip
\noindent\emph{First loss, small last face.}
Suppose $\delta=16m(m-1)/D$ and $s<P/2$. Take $A'=A$. Removing the last zero face of $B$ leaves $b=|B|-s\ge a+P/2$ points. Divide the corresponding monomials by $x_m$ and denote this family of degree $D-1$ by $F$. It remains closed under replacing a label by an earlier one, since the replacement can be made while reserving one copy of $x_m$.

Fix $1\le j<m$. Put $k'=m-j$, the number of later variables, and fix the exponents of $x_0,\ldots,x_{j-1}$. Let $t$ be the degree left to distribute. If $q$ members of this fiber of $F$ avoid $x_j$, its full size is at least
\begin{equation}\label{faceprop}
 q\sum_{u=0}^t\frac{N_{k'-1}(u)}{N_{k'-1}(t)}
   =q\frac{t+k'}{k'} .
\end{equation}
For a uniform monomial of degree $t$ on the $k'$ later variables, delete a uniformly chosen occurrence. The result is uniform in degree $t-1$, because the incoming multiplicities at each output $v$ sum to $\sum_i(v_i+1)=t-1+k'$. Iterate to degree $u$. The descendants of the $q$ selected monomials must therefore occupy at least their original fraction of degree $u$. Moving the deleted copies to $x_j$ gives elements of $F$, distinct for different $u$. This proves \eqref{faceprop}.

For $t\ge k'D/(16m)$, the face fraction in \eqref{faceprop} is at most $16m/D$. Summing over such fibers loses at most $16mb/D$ members for this $j$. For smaller $t$ we count every possible monomial, regardless of membership in $F$. Put $v=\lfloor k'D/(16m)\rfloor$. The earlier variables have total $D-1-t$, and the later variables have total at most $v$. Thus the number we must remove is at most
\begin{align*}
 N_{m-k'-1}(D)\binom{v+k'}{k'}
 &\le P\left(\frac{m-1}{D}\,3\left(1+\frac{D}{16m}\right)\right)^{k'}\\
 &\le P(3/16)^{k'} .
\end{align*}
For the first inequality, lowering the dimension parameter of $P$ by one costs a factor at most $(m-1)/D$ at each step. Also $k'!\ge(k'/3)^{k'}$ by integrating $\log x$ from $1$ to $k'$. For the second inequality use $(m-1)/D\le1/(32m)$.

Summing over $j$, the large-$t$ losses total at most $\delta b$. The small-$t$ losses total at most $3P/13<P/4$. Restore the reserved factor of $x_m$. The result $B'$ is positive in every retained coordinate and
\[
 |B'|\ge(1-\delta)b-P/4\ge(1-\delta)a
\]
by $\delta\le1/2$.

\smallskip
\noindent\emph{Second loss, large last face.}
Suppose $\delta=2L(m-1)^2/(D+m-1)$ and $s\ge P/2$. Retain $B'$ as in the first case. Let $l$ count the last coordinates occurring in $A$. Translating the last zero face of $B$ by one point from each corresponding layer of $A$ gives $l$ disjoint sets in $C$. Hence $ls\le|C|<La$. Each layer of $A$ has at most $Q$ points on any one of its first $m-1$ zero faces. Removing them all gives
\[
 |A'|\ge a-(m-1)Ql\ge a-2(m-1)QLa/P=(1-\delta)a.
\]

\smallskip
\noindent\emph{Second loss, small last face.}
Finally suppose $\delta=2L(m-1)^2/(D+m-1)$ and $s<P/2$. Take $A'=A$ and again retain the $b\ge a+P/2$ points of $B$ positive in the last coordinate. For $j<m$, fix all retained coordinates other than $j,m$ to a tuple $v$. On the $j$th zero face in this fiber the possible positive last coordinates form an interval $1,\ldots,t_v$ by downward closure. Transferring units to $j$ while retaining at least one in coordinate $m$ gives at least $t_v(t_v+1)/2$ points in the fiber. There are at most $Q$ fibers. Cauchy--Schwarz gives
\[
 \sum_v t_v\le\sqrt{2Qb}.
\]
After all remaining faces are removed the resulting $B'$ has at least $b-(m-1)\sqrt{2Qb}$ points. Since $\delta\le1/2$ and $L\ge m-1$, we have $\delta(1-\delta)\ge L(m-1)Q/P\ge(m-1)^2Q/P$. Thus
\begin{align*}
 b-(1-\delta)a&\ge\delta b+(1-\delta)P/2\\
 &\ge\sqrt{2\delta(1-\delta)Pb}\ge(m-1)\sqrt{2Qb}.
\end{align*}
This proves $|B'|\ge(1-\delta)a$.

In each case \eqref{enoughfaces} holds. Lemma~\ref{boxes} now gives
\[
 |C|\ge 2^m\sqrt{1-\delta}\,a\ge La,
\]
contrary to the assumption. This proves Theorem~\ref{productL}.
\end{proof}

\subsection{The degree scale and its order of growth}

\begin{corollary}\label{boundary}
Suppose there is a real $L$ with $\max(r,m-1)\le L<2^m$ satisfying \eqref{loss} with $D=d$. For any $r$ generating degrees at least $d$, general forms give injective maps through degree $2d-1$. In particular either of the following is sufficient.
\begin{enumerate}
\item $r<2^m$ and $d\ge16m(m-1)2^m$.
\item $m-1\le r\le 2^m/\sqrt2$ and $d+m-1\ge4r(m-1)^2$.
\end{enumerate}
In this interval the quotient dimensions are exactly the coefficients of the untruncated expression in \eqref{series}.
\end{corollary}
\begin{proof}
Both losses decrease with $D$, so use $L_i=L$ at $T=2d-1$ in Lemma~\ref{Lcriterion}. In the first case take $L=2^m-1$, for which the first loss is at most $2^{-m}\le1-L^2/4^m$. In the second take $L=r$, for which the second loss is at most $1/2\le1-L^2/4^m$. The coefficient assertion follows because no pair of generating degrees sums to less than $2d$.
\end{proof}

The first bound has the right order in $m$ if one asks for injectivity through $2d-1$ uniformly below $2^m$. Indeed for $r=2^m-1$ equations of degree $d$ the dimension comparison would force
\[
 1-2^{-m}\le\frac{N(2d-1)}{2^m N(d-1)}
 =\prod_{j=0}^{m-1}\left(1-\frac{j}{2(d+j)}\right)
 \le\exp\left(-\frac{m(m-1)}{4(d+m-1)}\right).
\]
The last inequality follows from $1-x\le e^{-x}$. Taking logarithms and using $-\log(1-x)\le x/(1-x)$ gives the necessary inequality
\[
 d+m-1\ge \frac{m(m-1)(2^m-1)}4 .
\]
This comparison concerns injectivity. When the dimension comparison is reversed, a prediction of maximal rank would instead require surjectivity.

The weighted criterion can accommodate more than $2^m$ generators. Under the degree hypothesis of part~(1) of Corollary~\ref{boundary}, let $T=2d-1$. Use $2^m-2$ generators of degree $d$ together with up to $\lfloor N(T)/(2^m-1)\rfloor$ of degree $T$. For the first group take $L_i=2^m-1$, for the second $L_i=N(T)$ by $e_i=0$. Their reciprocal weights sum to at most one. This proves injectivity throughout the interval for this mixed list.

\subsection{Passing to a module with a regular sequence}\label{module}

There is a useful extension of any injectivity test in this paper. Let $S$ be a standard graded $k$-algebra and $M$ a nonnegatively graded $S$-module with finite-dimensional graded pieces. Suppose $y_1,\ldots,y_n\in S_1$ is $M$-regular, so each $y_i$ acts injectively after quotienting by the preceding elements and the final quotient is nonzero.

\begin{proposition}\label{moduleprop}
If the map \eqref{map} for general forms in $R$ is injective in degree $T$, then general $f_i\in S_{d_i}$ give injective maps
\[
 \bigoplus_i M_{t-d_i}\longrightarrow M_t,\qquad
 (v_i)\longmapsto\sum_i f_i v_i
 \qquad(0\le t\le T).
\]
\end{proposition}

\begin{proof}
Map $R$ to $S$ by $x_i\mapsto y_i$. Lift a homogeneous basis of $M/(y_1,\ldots,y_n)M$ to elements $v_\nu$ of $M$ of degrees $b_\nu$. There is a surjection $\bigoplus_\nu R(-b_\nu)\to M$ taking the unit of each summand to $v_\nu$. Indeed after subtracting a linear combination of the lifts, a given element is a sum of $y_i$ times elements of smaller degree. Induction on degree proves surjectivity. Regularity gives the equality
\[
 \sum_\nu z^{b_\nu}=(1-z)^n H_M(z)
\]
by taking the cokernel of each injective multiplication by $y_i$. Thus the surjection is an isomorphism in each degree.

Choose $f_i$ to be images of one tuple in $R$ giving injectivity at degree $T$ and hence in every smaller degree. On the summand with index $\nu$ we use this same tuple in degree $t-b_\nu$. This is a witness for all the desired injections, and nonvanishing of minors proves the generic assertion.
\end{proof}

For instance, in $k[x_1,\ldots,x_n,y_1,\ldots,y_c]$ impose arbitrary monic homogeneous equations
\[
 G_j\in k[x_1,\ldots,x_n,y_1,\ldots,y_j],\qquad
 \deg G_j=\deg_{y_j}G_j=a_j\ge1 \quad(1\le j\le c)
\]
monic in their indicated variables. The quotient $S$ has the free $R$-basis $\prod_j y_j^{b_j}$, $0\le b_j<a_j$, by successive monic division. This also proves regularity of the $x_i$ on $S$ without any geometric assumptions about the equations. Applying the proposition with $M=S$ and the hypotheses of Corollary~\ref{boundary} gives
\[
 H_{S/(f_i)}(z)\equiv
 \frac{\prod_j(1-z^{a_j})\prod_i(1-z^{d_i})}{(1-z)^{n+c}}
 \pmod{z^{2d}} .
\]
The fixed equations may have degrees much smaller than $d$. In particular the product over them can already contribute terms of high order in the inclusion-exclusion expansion before degree $2d$.

\section{Multiplication modulo a fixed equation}\label{filtered}

We return to $R=k[x_1,\ldots,x_n]$ with $n=m+1\ge3$. Let $G\in R_a$ be nonzero, $a\ge1$. Write
\[
 B_G=R/(G),\qquad B_a(t)=\dim(B_G)_t=N(t)-N(t-a).
\]
The formula follows by multiplication by $G$ in the domain $R$. It is independent of the coefficients of $G$.

\subsection{From the restricted tuple map to multiplication by a form}

Consider the map
\begin{equation}\label{restricted}
 M_T(G):\bigoplus_i(B_G)_{T-d_i}\longrightarrow (B_G)_T,
 \qquad (u_i)\longmapsto\sum_i f_i u_i .
\end{equation}
If \eqref{restricted} is onto, then $(A/GA)_T=0$ and $G:A_{T-a}\to A_T$ is onto. If it is injective, lift a relation $Gg=\sum_i f_i u_i$ to the polynomial ring. Each $u_i$ must be a multiple $Gv_i$ by reduction modulo $G$, with $v_i=0$ if the degree is too small. Cancelling $G$ gives $g=\sum_i f_i v_i$, proving injectivity on $A$. In particular maximal rank of \eqref{restricted} suffices for maximal rank of multiplication by $G$.

For $a=1$ this is the classical hyperplane approach to the weak Lefschetz property. See Migliore and Miró-Roig \cite{MM}, Migliore, Miró-Roig and Nagel \cite[eq.~(2.1)]{MMN} and the unequal-degree discussion in \cite[\S5]{G}. Recall that an Artinian standard graded algebra has the weak Lefschetz property if multiplication by some linear form has maximal rank in every degree. For the strong Lefschetz property every positive power of the same form must have maximal rank in every degree. We use the convention that the field concentrated in degree zero has both properties. A fixed linear form in the polynomial ring can then have zero image.

\begin{proposition}\label{weak}
Suppose at least $2^{n-2}$ generators have the minimum degree $d$. For any ordered basis $\ell_1,\ldots,\ell_n$ of $R_1$ fixed in advance, general forms of the prescribed degrees give maximal rank in every degree for
\[
 \ell_j:\big(A/(\ell_1,\ldots,\ell_{j-1})\big)_{T-1}
 \longrightarrow\big(A/(\ell_1,\ldots,\ell_{j-1})\big)_T
 \qquad(1\le j\le n).
\]
In particular if $r\ge n$, all these quotients are Artinian and have the weak Lefschetz property.
\end{proposition}
\begin{proof}
After restricting to any coordinate subspace specified by this basis, the images of the generators are still general, since the map of parameter spaces is surjective linear. In $n-j\ge2$ remaining variables, apply Proposition~\ref{mixed} to the map after also killing $\ell_j$. Whenever all tests succeed there is maximal rank, and if any test fails the minimum-degree indices fail and already contribute total weight at least $2^{n-2}/2^{n-j-1}\ge1$. At $2d-1$ the minimum-degree terms alone give surjectivity by \eqref{crit}. Thus the restricted map has maximal rank until surjectivity, which persists. The one-variable restricted ring has full image from degree $d$ on and zero source earlier. Finally on the one-variable quotient $k[y]/(y^d)$ the last multiplication is immediate. Apply the preceding cancellation argument at each step. Only finitely many opens need be intersected.

If $r\ge n$, specialize the first $n$ generators to $x_i^{d_i}$ for $1\le i\le n$. Every monomial of degree $1+\sum_{i=1}^n(d_i-1)$ lies in this ideal. Surjectivity there persists on a nonempty open, giving the asserted finiteness.
\end{proof}

For comparison, \cite[Cor.~5.6]{G} treats the count $2^{n-2}$ in equal degrees for fixed $n\ge6$ and large $d$ under a characteristic hypothesis, and gives information beyond the first pair degree below that count. The argument above uses the mixed estimates at every degree and in every characteristic. Successive hyperplane sections give no direct control on repeated multiplication by the \emph{same} linear form. We next address the corresponding nonreduced hypersurfaces.

\begin{lemma}\label{special}
Suppose the generic map \eqref{restricted} for $G=x_1^a$ has maximal rank in some finite list of target degrees. The same conclusion holds for any fixed $G\ne0$ of degree $a$, and simultaneously for any finite list of prescribed equations tested separately, provided the hypothesis holds for their respective powers.
\end{lemma}
\begin{proof}
Choose coordinates and scale $G$ to have $G(1,0,\ldots,0)=1$. This is possible over $k$ by infinitude. Put $G_u=G(x_1,ux_2,\ldots,ux_n)$. At $u=0$ this is $x_1^a$, and for $u\ne0$ it is equivalent to $G$ by a linear change. For each $T$ the rank of \eqref{restricted} equals the rank of the map in $R$ with columns of $M_T$ and $G_u R_{T-a}$ adjoined, minus $N(T-a)$. Its source and target dimensions in the quotient are constant. Choose a tuple giving maximal ranks at zero. Suitable minors remain nonzero for some common nonzero $u$, yielding, by a coordinate change, a witness for $G$. Openness and finite intersection conclude.
\end{proof}

\subsection{The components of a functional}

Write $R=S[x]$ with $x=x_1$ and $S=k[x_2,\ldots,x_n]$. Set
\[
 Q(t)=N_{m-1}(t)=\dim S_t,\qquad N(t)=\sum_{j=0}^t Q(j)
 \quad(t\ge0).
\]
Fix $T$ and initially $G=x^a$. We may replace $a$ by $\min(a,T+1)$ for the computations through $T$. Write a functional on $(B_G)_T$ as a functional $\lambda$ on $R_T$ vanishing on $x^aR_{T-a}$, with components
\[
 \lambda_b(v)=\lambda(x^b v)\qquad
 (v\in S_{T-b},\ 0\le b<a).
\]
The number of coordinates of $\lambda_b$ is $v_b=Q(T-b)$, and $\sum_bv_b=B_a(T)$.

For one active generating degree $D_0$ put $e=T-D_0$, $h=D_0-e$. Assume $h\ge1$. For row and column indices $0\le i\le e$, $0\le j\le D_0$, denote by $p_{ij}$ the rank of the $\lambda$-pairing on
\[
 x^iR_{e-i}\times x^j R_{D_0-j}
\]
and set $p_{e+1,j}=0$. The rank $p_{00}$ is unchanged on passing to $B_G$ because the spaces of multiples of $G$ are in the kernels. Put
\begin{equation}\label{rows}
 I=\min(e,a-1),\quad u_i=Q(e-i),\quad
 k_i=p_{i0}-p_{i+1,0},\quad z_i=k_i/u_i\qquad(0\le i\le I).
\end{equation}
Here $k_i$ denotes a row increment, local to the filtered argument. We have
\[
 0\le k_i\le u_i,\qquad \sum_{i=0}^I k_i=p_{00},\qquad
 \sum_{i=0}^I u_i=B_a(e).
\]
Indeed removing the rows of exact $x$-exponent $i$ removes only $u_i$ rows, and all rows of exponent at least $a$ pair to zero.

Take an algebraically closed ground field $F$ containing $k$ and allow $\lambda$ to have coordinates in any extension of $F$. Write
\[
 L_b=F(\lambda_b,\ldots,\lambda_{a-1}),\quad L_a=F,\qquad
 c_b=\frac{\trdeg_{L_{b+1}} L_b}{v_b}.
\]
Thus $0\le c_b\le1$ and $\trdeg_F F(\lambda)=\sum_b v_b c_b$. We will bound the cost of adjoining each component once the higher components have been fixed.

\begin{lemma}\label{slice}
Take $0\le b<a$, $0\le i\le\min(e,b)$, $j=b-i\le D_0$ and set $E=e-i$, $D=D_0-j$, so $E+D=T-b$. Let $U\subseteq S_E$, $V\subseteq S_D$ be the images modulo $x$ of the two kernels of the pairing
\[
 R_E\times R_D\longrightarrow L_b,\qquad (u,v)\longmapsto\lambda(x^buv),
\]
with spaces extended to $L_b$. Then
\begin{align}
 v_b c_b&\le\codim_{S_{T-b}}(UV),\label{layercost}\\
 \codim U&=p_{ij}-p_{i+1,j}\le k_i,\qquad
 \codim V\le p_{ij}\le\sum_{t=i}^I k_t .\label{layerco}
\end{align}
If $D\ge E$, then $V\supseteq U S_{D-E}$. In particular, if $E=0$ then $c_b\le z_i$.
\end{lemma}

\begin{proof}
All coefficients of the pairing belong to $L_b$. Its rank is $p_{ij}$. Taking the quotient of the row image by the image of $xR_{E-1}$ gives the dimension $p_{ij}-p_{i+1,j}$ and identifies the quotient with $S_E/U$. Restricting columns to $x^jR_{D_0-j}$ is a linear map on row images carrying the entire row image and its next layer onto the corresponding restricted images. The induced map of quotients is surjective. Thus the dimension just found is at most $k_i$. Reduction of the other kernel modulo $x$ gives $\codim V\le p_{ij}$, and $p_{ij}\le p_{i0}$ gives the remaining bound.

To prove \eqref{layercost}, the space of $F$-derivations of $L_b$ vanishing on $L_{b+1}$ has dimension at least $\trdeg_{L_{b+1}}L_b$ over $L_b$. Indeed by Lemma~\ref{count}'s field calculation the entire space of $F$-derivations has dimension $\trdeg_F L_b$. Restriction lands in the space of $F$-derivations of $L_{b+1}$ with values in $L_b$, of dimension $\trdeg_F L_{b+1}$. The same basis calculation applies with values in the larger field. This argument does not require $L_{b+1}$ to be perfect.

Such a derivation gives an infinitesimal change of $\lambda_b$ and the zero change of every higher component. Its values on $\lambda_b$ determine it. Differentiate $\lambda(x^buv)=0$ for a pair of kernel vectors. The terms differentiating $u$ and $v$ vanish by the two kernel conditions. The remaining term depends only on the reductions of $u,v$ modulo $x$, since all higher components were fixed. Hence these independent variations annihilate $UV$. This proves \eqref{layercost}.

Finally a row kernel element times any form of degree $D-E$ belongs to the column kernel by multiplication of test forms. Reduction proves the inclusion. At $E=0$ the space $U$ is zero or consists of all constants. In the former case $k_e=1$ and in the latter $UV=S_D$. Both give the last assertion.
\end{proof}

\subsection{Combining the layers}

For each $b$ we may use several indices $i$ in Lemma~\ref{slice}. We record how the resulting choices are made simultaneously. Write
\[
 U_*=\sum_i u_i=B_a(e),\qquad V_*=\sum_b v_b=B_a(T),\qquad M=V_*/U_* .
\]
The ratios $v_i/u_i$ increase weakly with $i$ for $0\le i\le I$, by the identity
\begin{equation}\label{prefixes}
 \frac{Q(T-i)}{Q(e-i)}=
 \prod_{j=1}^{m-1}\left(1+\frac{D_0}{e-i+j}\right).
\end{equation}
Thus the ratio of any two corresponding prefix sums is at most $M$, including when the numerator of $M$ has additional terms beyond $I$.

\begin{lemma}\label{interval}
Let $J_b$ be nonempty integer intervals in $[0,I]$ with right endpoints $\min(e,b)$. Suppose $c_b\le\min_{i\in J_b}z_i$. Let $L\ge M$ satisfy
\begin{equation}\label{inttest}
 \sum_{b:\,J_b\subseteq[p,q]}v_b\le L\sum_{i=p}^q u_i
 \qquad(1\le p\le q\le I).
\end{equation}
Then $\trdeg_F F(\lambda)\le L p_{00}$.
\end{lemma}
\begin{proof}
For an interval $[0,q]$ with $q<I$, only $b\le q$ can contribute, and \eqref{prefixes} gives the same estimate. For $[0,I]$ it follows from the definition of $M$. For $y\in[0,1]$ decompose $\{i:z_i>y\}$ into maximal consecutive intervals. The condition $\min_{i\in J_b}z_i>y$ means that $J_b$ is contained in exactly one such interval. Applying the interval inequalities and integrating yields
\[
 \sum_b v_b c_b\le\int_0^1\sum_{b:\,\min_{i\in J_b}z_i>y}v_b\,dy
 \le L\int_0^1\sum_{i:\,z_i>y}u_i\,dy=L p_{00}.
\]
All sums are finite.
\end{proof}

We also record the incidence step for use with these bounds. For a fixed equation $G$ over $F$, take a generic tuple of $f_i$ with all coefficients independent over $F$. Suppose \eqref{restricted} has generic cokernel dimension $\beta>0$, and let $\lambda$ be a generic vector in the affine annihilator as in Lemma~\ref{count}. Put $V_*=B_a(T)$, $U_i=B_a(T-d_i)$ and denote the individual full pairing ranks by $q_i$. Then
\begin{equation}\label{restinc}
 \beta+\sum_i' q_i\le C_\lambda:=\trdeg_F F(\lambda)\le V_*,
 \qquad 1\le q_i\le U_i .
\end{equation}
Indeed for fixed $\lambda$ each $f_i$ satisfies $q_i$ independent equations in its original coefficients. Every monomial factors before reduction, so any nonzero $\lambda$ has positive rank at each active index. The proof of Lemma~\ref{count} now gives \eqref{restinc} without any change in the parameter count. In particular if each active index gives $C_\lambda\le V_* q_i/U_i$, then \eqref{restricted} has maximal rank. For if $\beta>0$,
\[
 \beta\le C_\lambda\left(1-\frac{\sum_i'U_i}{V_*}\right)
 \le V_*-\sum_i'U_i ,
\]
where the factor in parentheses is necessarily positive. This is the dimension bound needed for injectivity.

\section{Strong Lefschetz maps and prescribed hypersurfaces}\label{strong}

A normalized estimate in $S$ now supplies eligible intervals for Lemma~\ref{interval}. Define $H(0)=0$ and, for $v\ge1$, let $H(v)$ be the least nonnegative integer $h$ with
\[
 v(m-2h)\le h(h-1).
\]
Solving the quadratic gives
\[
 H(v)=\left\lceil\frac12-v+\sqrt{v^2+(m-1)v+\frac14}\right\rceil .
\]
This is the test of Theorem~\ref{normalized} in $m$ variables. The integer function $H$ is nondecreasing by persistence of the test and bounded above by $c=\lceil m/2\rceil$. For $v\ge m^2$ it equals $c$, since each smaller $h$ satisfies $m-2h\ge1$ and $h(h-1)<m^2$.

Put
\begin{equation}\label{Cm}
 C_m=\max_{0\le w\le m^2}
       \frac{N(2w+1+H(w+1))}{N(w)},
 \qquad w\ \text{integral}.
\end{equation}
The maximum is unchanged if taken over all integers $w\ge0$. From $w=m^2$ onward the added amount $1+H(w+1)$ is $1+c$. With this fixed value the ratio decreases weakly to $2^m$ by \eqref{step} in $m+1$ variables. In particular $C_m\ge2^m$.

\subsection{Bounding the contribution of a single generating degree}

\begin{proposition}\label{refined}
In the setting of Section~\ref{filtered} with $G=x^a$, assume $h\ge H(e)$ and $h\ge1$. For every functional $\lambda$,
\begin{equation}\label{refbound}
 \trdeg_F F(\lambda)\le
      \max\{C_m,B_a(T)/B_a(e)\}\,p_{00}.
\end{equation}
\end{proposition}
\begin{proof}
Use
\[
 J_b=\{0\le i\le\min(e,b):h+2i-b\ge H(e-i)\}.
\]
These sets are intervals because their left-hand test expression increases and the right-hand expression decreases with $i$. The right endpoint $\min(e,b)$ is eligible. When $b\le e$ use $h+b\ge H(e)$, and otherwise use $T-b\ge0=H(0)$. For $i\in J_b$, $E=e-i$ and $D=D_0-b+i$ satisfy $D-E\ge H(E)\ge0$, so $j=b-i$ is an allowable column index. If $E>0$ then $H(E)\ge1$. Lemma~\ref{slice} and Theorem~\ref{normalized} in $S$ now give
\[
 c_b\le 1-\frac{\dim(U^2 S_{D-E})}{Q(E+D)}
       \le\frac{\codim U}{Q(E)}\le z_i.
\]
The same conclusion for $E=0$ is in Lemma~\ref{slice}.

It remains to check \eqref{inttest}. Fix $1\le p\le q\le I$ and put
\[
 w=e-p,\qquad z=e-q,\qquad F_0=2w+1+H(w+1).
\]
For $J_b\subseteq[p,q]$, the index $p-1$ is in range but fails the test, so
\[
 h+2(p-1)-b\le H(w+1)-1,\qquad T-b\le F_0 .
\]
Also $b\le q$ when $z>0$ by the right endpoint condition, giving $T-b\ge D_0+z$ then. Distinct $b$ give distinct degrees $T-b$. Using partial sums of $Q$, the numerator and denominator of the interval ratio are bounded as follows, assuming at least one contribution:
\begin{align*}
 \sum_{b:\,J_b\subseteq[p,q]}v_b
 &\le\begin{cases}
 N(F_0)&z=0,\\
 N(F_0)-N(D_0+z-1)&z>0,
 \end{cases}\\
 \sum_{i=p}^q u_i&=N(w)-N(z-1).
\end{align*}
For $z=0$ the ratio is bounded by \eqref{Cm}. When $z>0$,
\[
 D_0=e+h\ge w+1+H(w+1)=F_0-w .
\]
For fixed $s\ge0$, $N(t+s)/N(t)$ decreases weakly in $t$, by the product formula. Since $z-1<w$ it follows that
\[
 \frac{N(D_0+z-1)}{N(z-1)}
 \ge\frac{N(D_0+w)}{N(w)}\ge\frac{N(F_0)}{N(w)}.
\]
Subtracting these terms leaves the interval ratio bounded above by $N(F_0)/N(w)\le C_m$. Lemma~\ref{interval} proves \eqref{refbound}.
\end{proof}

\subsection{Proof of the prescribed-equation theorem}

\begin{proof}[Proof of Theorem~\ref{fixedmain}]
For each $d\le T<2d$ write $e=T-d$ and $h=d-e$. Since $C_m\ge2^m$, the degree-$d$ forms alone give vanishing from $2d-1$ on by Theorem~\ref{main}. If $h<H(e)$ then the scalar test also fails in $R$, because $e(m-2h)>h(h-1)$. In this case $N(T)/N(e)<2^m$, and the same minimum-degree forms already span $R_T$. The restricted tuple map is therefore onto for every $G$ at such $T$. Below $d$ its source is zero.

Now assume $h\ge H(e)$, and first take $G=x^a$. For each active $d_i$, the corresponding $h_i\ge h$ and $e_i\le e$ give $h_i\ge H(e_i)$. With $V_*=B_a(T)$, $U_i=B_a(e_i)$ and $U=B_a(e)$, Proposition~\ref{refined} bounds
\[
 C_\lambda\le\max\{C_m,V_*/U_i\}\,q_i .
\]
If $V_*/U\le C_m$, the degree-$d$ terms alone give $\sum_i' q_i\ge C_\lambda$, contradicting \eqref{restinc} for any positive generic cokernel. Otherwise $V_*/U_i\ge V_*/U>C_m$ for all active indices, so the last conclusion of Section~\ref{filtered} gives maximal rank. Lemma~\ref{special} passes these statements to any finite list of fixed equations. Only the degrees through $2d-1$ need be considered, since the ambient target is spanned thereafter.

The cancellation argument for \eqref{restricted} gives maximal rank of multiplication by each prescribed $G$. For the quotient by $G$ the untruncated coefficient through $2d-1$ is
\[
 B_a(T)-\sum_i B_a(T-d_i).
\]
Indeed products involving two of the $f_i$ only begin in degree $2d$, while $1-z^a$ has already been incorporated in $B_a$. Thus maximal rank modulo $G$ gives the positive truncation, with a first zero by $2d-1$. For the ambient quotient use Proposition~\ref{mixed}, as in Proposition~\ref{weak} with $n$ variables.

Finally take the finite list $x,x^2,\ldots,x^{2d-2}$ for any prescribed nonzero linear form $x$. Higher powers have zero target or zero source in every degree. The quotient is Artinian by the vanishing already proved. This is precisely the strong Lefschetz assertion, also for $d=1$.
\end{proof}

\begin{example}\label{jordanex}
The following values illustrate the size of the sufficient count. For each column the indicated maximizing $w$ can be checked from \eqref{Cm}. One may shorten the calculation by using \eqref{step} on each interval of constant $H(w+1)$, since the maximum there occurs at an endpoint.
\begin{center}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$m$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\
\midrule
$w$ & $0$ & $0$ & $0$ & $2$ & $1$ & $0$ & $0$ & $2$\\
$H(w+1)$ & $1$ & $2$ & $2$ & $3$ & $3$ & $3$ & $3$ & $4$\\
$C_m$ & $6$ & $20$ & $35$ & $429/7$ & $132$ & $330$ & $495$ & $884$\\
\bottomrule
\end{tabular}
\end{center}

For instance take six general sextics in three variables. The dimensions of the quotient from degree zero to its last nonzero component are
\[
 (1,3,6,10,15,21,22,18,9).
\]
For any prescribed nonzero cubic $G$, the degree-$7$ map $G:A_4\to A_7$ is injective with cokernel of dimension three, and the degree-$8$ map $G:A_5\to A_8$ is onto with kernel of dimension twelve. Thus the dimensions modulo $G$ are
\[
 (1,3,6,9,12,15,12,3)
\]
before vanishing. The calculation applies, for example, when $G$ is a cube even in characteristic three.
\end{example}

\subsection{Size of the sufficient count}

The growth rate is sensitive to the rounding in $H$. Retaining that rounding will distinguish even and odd values of $m$.

\begin{theorem}\label{asymstrong}
As $m$ tends to infinity,
\[
 \frac{C_m}{2^m}=1+\frac{\gamma_m+o(1)}m,\qquad
 \gamma_m=
 \begin{cases}
 4 & m\text{ even},\\
 9/2 & m\text{ odd}.
 \end{cases}
\]
The same asymptotic holds for $\lceil C_m\rceil/2^m$.
\end{theorem}

\begin{proof}
Set
\[
 D_m(w)=\log\frac{N(2w+1+H(w+1))}{2^m N(w)} .
\]
Choose a maximizing $w$ for each $m$. Then $D_m(w)\ge0$ by \eqref{Cm} and its limiting comparison. We first prove $w/m\to\infty$. Otherwise along a subsequence $w/m\to\alpha$ for finite $\alpha\ge0$. The explicit formula gives $H(w+1)/m\to b=\sqrt{\alpha^2+\alpha}-\alpha$. Stirling's formula yields
\[
 D_m(w)/m\longrightarrow \Phi(2\alpha+b)-\Phi(\alpha)-\log2,
 \quad \Phi(y)=(1+y)\log(1+y)-y\log y
\]
with $\Phi(0)=0$. The formula also holds for $w=o(m)$, since $\log t!=t\log t-t+O(\log(t+2))$ including $t=0$ by the convention $0\log0=0$.

The limit is strictly negative at $\alpha=0$. If $\alpha>0$, keep $b$ fixed. The function $x\mapsto\Phi(2x+b)-\Phi(x)$ has positive derivative exactly when
\[
 \left(1+\frac1{2x+b}\right)^2>1+\frac1x,
 \quad\text{equivalently}\quad x(1-2b)>b^2.
\]
There is equality at $x=\alpha$ and $b<1/2$. Hence the function increases strictly for $x>\alpha$ to its limit $\log2$. Its value at $\alpha$ is strictly smaller. Both cases contradict maximality.

Write $H(w+1)=m/2+\Delta$ and $y=m^2/(8w)$ along a maximizing sequence. We have $m/w\to0$. Before rounding, the expansion of the square root is
\begin{align*}
 &\frac12-(w+1)+\sqrt{(w+1)^2+(m-1)(w+1)+1/4}\\
 &\hspace{22mm}=\frac m2-y+
 O\left(\frac m w+\frac{m^3}{w^2}\right).
\end{align*}
Indeed put $v=w+1$ and use $\sqrt{1+z}=1+z/2-z^2/8+O(z^3)$ with $z=(m-1)/v+1/(4v^2)$. It follows that $|\Delta|=O(1+m^2/w)$ and
\begin{equation}\label{rounding}
 \Delta\le1-y+O(m/w+m^3/w^2).
\end{equation}
The binomial product gives
\[
 D_m(w)=\sum_{j=1}^m\log\left(1+\frac{A_j}{2(w+j)}\right),
 \qquad A_j=m/2+1+\Delta-j .
\]
All arguments of the logarithm tend uniformly to one. Expand the denominator in the linear term to second order, and keep only the leading denominator in the quadratic term. Since $|A_j|=O(m)$, the total error is $O(m^4/w^3)$. Hence
\begin{align*}
 D_m(w)
 &=\frac{\sum_j A_j}{2w}
    -\frac{\sum_j jA_j}{2w^2}
    -\frac{\sum_j A_j^2}{8w^2}
    +O(m^4/w^3)\\
 &=\frac{m(\Delta+1/2)}{2w}
     +\frac{m^3}{32w^2}
     +O\left(\frac{m^2}{w^2}+\frac{m^4}{w^3}\right).
\end{align*}
For the second line, replacing $A_j$ by $m/2-j$ in the two second-order sums costs $O(m^2(1+|\Delta|)/w^2)$ since $|\Delta|=O(m)$. The identities for sums of integers and squares then give the two contributions $m^3/(24w^2)$ and $-m^3/(96w^2)$ up to $O(m^2/w^2)$.

Combining with \eqref{rounding},
\begin{align}
 mD_m(w)&=4y(\Delta+1/2)+2y^2+O((y^2+y^3)/m)\label{asymexpand}\\
 &\le 6y-2y^2+O((y^2+y^3)/m).\notag
\end{align}
Because $y/m\to0$, any subsequence along which $y\to\infty$ would make the right side negative. Thus $y$ and $\Delta$ remain bounded at a maximum.

Fix a parity class of $m$. Pass to a subsequence with $y\to Y$ and $\Delta$ constant, say $\Delta=\Delta_0$. This is possible by boundedness and the integer or half-integer spacing of $\Delta$. The rounding rule gives
\[
 Y\ge0,\qquad -\Delta_0\le Y\le1-\Delta_0 .
\]
The limiting expression $4Y(\Delta_0+1/2)+2Y^2$ is convex in $Y$ on this interval. At a zero endpoint it vanishes. At $Y=-\Delta_0$ the value is $2Y-2Y^2\le1/2$. At $Y=1-\Delta_0$ it is $6Y-2Y^2$, which has maximum $4$ on nonnegative integers and $9/2$ on nonnegative half-integers. This proves the asserted upper bounds for the respective limit superiors of $m\log(C_m/2^m)$.

For the reverse bounds fix $0<\epsilon<1/4$. Take $Y=1-\epsilon$ for even $m$ and $Y=3/2-\epsilon$ for odd $m$, and let $w=\lfloor m^2/(8Y)\rfloor$. These indices are admissible for large $m$. The same expansion, valid whenever $w/m\to\infty$, gives $\Delta=0$ eventually in the even case and $\Delta=-1/2$ eventually in the odd case. Let $m$ tend to infinity along its parity class in \eqref{asymexpand}, and then let $\epsilon$ decrease to zero. The two lower bounds are $4$ and $9/2$. Exponentiating gives the formula. Rounding $C_m$ up changes the ratio by less than $2^{-m}$.
\end{proof}

\section{Prescribed equations when the degree grows with the dimension}\label{layers}

The sufficient count of Theorem~\ref{fixedmain} is uniform in the generating degree. In the range $d/m\to\kappa>0$, Corollary~\ref{asym} gives a much smaller count for the ambient series alone. We now obtain a comparable count for strong Lefschetz maps by incorporating the random splitting argument into the proof of Lemma~\ref{interval}. The point is that the two projected kernels in Lemma~\ref{slice} may have different codimensions. The larger of the two cannot simply be replaced by the smaller one.

\subsection{A finite comparison}

Use the notation $Q(t)=N_{m-1}(t)$ and $N(t)=N_m(t)$. For integers $1\le L\le H\le d$, put $w_*=d-H$ and
\begin{align}
 F_1&=\max_{0\le w\le w_*}\frac{N(2w+L+1)}{Q(w)},\notag\\
 J_1&=2\sum_{E=1}^{w_*}\sum_{D=E+L}^{2d}\frac{Q(E+D)}{Q(D)}.\label{FJ}
\end{align}
Here $H$ without an argument is an integer, independent of the function $H(v)$ of Section~\ref{strong}.

\begin{theorem}\label{finiteprop}
Suppose
\begin{equation}\label{finiteLH}
 2(1+d/m)^2\left(\frac d{d+m-1}\right)^L\le1,\qquad
 F_1+J_1\le\frac{Q(2d-H)}{Q(d-H)} .
\end{equation}
For general forms of arbitrary degrees $d_i\ge d$ and any finite list of nonzero homogeneous equations $G$ of positive degrees fixed before choosing the tuple, the following statements hold separately for each $G$.
\begin{enumerate}
\item The maps $M_T(G)$ and multiplication by $G$ on $A$ have maximal rank through target degree $2d-H$.
\item If $\sum_i B_a(2d-H-d_i)\ge B_a(2d-H)$, where $a=\deg G$, the Hilbert series of $A/GA$ satisfies the full formula \eqref{fixedseries}.
\end{enumerate}
For common degree $d$ the count $r\ge N(2d-H)/N(d-H)$ gives the ambient series and the strong Lefschetz property.
\end{theorem}

\begin{proof}
As in Lemma~\ref{special} take $G=x^a$. Fix a target $d\le T\le2d-H$ and a single active generating degree $D_0$. In the notation of Section~\ref{filtered},
\[
 e=T-D_0\le d-H,\qquad h=D_0-e\ge H.
\]
Use the row data \eqref{rows} and the intervals
\[
 J_b=\{0\le i\le\min(e,b):\ h+2i-b\ge L\ \text{or}\ i=e\}.
\]
The upper endpoint $\min(e,b)$ belongs. If $i<e$ is eligible then $E=e-i>0$, $D=D_0-b+i\ge E+L$. If $i=e$ use $c_b\le z_e$ directly.

\smallskip
\noindent\emph{Unequal codimensions.}
For eligible $i<e$, take the projected kernels $U,V$ of Lemma~\ref{slice}. Their relative codimensions in $S_E,S_D$ are at most $z_i$ and
\[
 y_i=\frac{\codim V}{Q(D)}
 \le\frac{\sum_{t=i}^I u_t z_t}{Q(D)},
\]
respectively. Replace $U$ by a subspace of codimension $k_i$ in $S_E$, possible by \eqref{layerco}. This can only decrease the product dimension. Repeat the two splittings of Lemma~\ref{urnlemma}, now on $m$ labels. Each event has probability at least $(1-z_i)(1-y_i)$, while the overlap is at most
\[
 (1-z_i)^2+(1-\eta)z_i(1-z_i),\qquad \eta=\frac m{m+E}.
\]
The overlap uses only the first of the two subspaces. By \eqref{layercost} we obtain
\begin{equation}\label{nonbalanced}
 c_b\le z_i-\eta z_i(1-z_i)+2y_i(1-z_i).
\end{equation}
Using $\sum_{t=i}^I u_t\le N(E)=(1+E/m)Q(E)$, split the numerator in the expression for $y_i$ into its value with every $z_t$ replaced by $z_i$ and an excess. Since $E+L\le d$, successive ratios give
\[
 \frac{Q(E)}{Q(D)}\le \frac{Q(E)}{Q(E+L)}
 \le\left(\frac d{d+m-1}\right)^L,\qquad
 \frac{2N(E)}{Q(D)}\le\eta
\]
by the first inequality of \eqref{finiteLH}. Therefore
\[
 2y_i\le \eta z_i+\frac{2}{Q(D)}
              \sum_{t>i}u_t(z_t-z_i)_+ ,
\]
where $x_+=\max(x,0)$ for real numbers. The first term cancels the negative contribution of \eqref{nonbalanced}. Dropping a factor $1-z_i\le1$ gives
\begin{equation}\label{nonprefix}
 c_b\le z_i+\frac{2}{Q(D)}\sum_{t>i}u_t(z_t-z_i)_+ .
\end{equation}

\smallskip
\noindent\emph{The interval comparison with an error term.}
As before put $M=B_a(T)/B_a(e)$. By \eqref{prefixes} and monotonicity of $Q(t+d)/Q(t)$,
\begin{equation}\label{needed}
 M\ge R_0:=\frac{Q(T)}{Q(e)}
 \ge\frac{Q(2d-H)}{Q(d-H)}
 \ge F_1+J_1.
\end{equation}
Indeed $T=e+D_0$, $D_0\ge d$ and $e\le d-H$. For each $b$ choose $i_b\in J_b$ minimizing $z_i$. Apply \eqref{nonprefix} at $i_b$, omitting its extra sum if $i_b=e$.

For $s\in[0,1]$ put $A_s=\{t:z_t>s\}$. Integrate the right sides of these bounds using
\[
 z_{i_b}=\int_0^1\mathbf1_{\{J_b\subseteq A_s\}}\,ds,\qquad
 (z_t-z_{i_b})_+=\int_0^1\mathbf1_{\{z_{i_b}\le s<z_t\}}\,ds.
\]
At each level decompose $A_s$ into maximal consecutive intervals. There are three types of contributions to bound.
\begin{enumerate}
\item If an interval starting at zero occurs, the first integral contributes for this interval at most $M$ times its $u$-mass by the prefix comparison of Lemma~\ref{interval}.
\item For a component $[p,q]$ starting at $p>0$, the first integral contributes only for $J_b\subseteq[p,q]$. Then $p-1$ fails eligibility, so $T-b\le2(e-p)+L+1$. Summing $v_b$ over these $b$ costs at most $N(2(e-p)+L+1)\le F_1u_p$.
\item The second integral contributes to $u_t$ only when $t\in A_s$ and $i_b<t$ is missing from $A_s$. Hence $t$ lies outside the component starting at zero. Its total coefficient is at most $J_1$, because for these $b$ we use the terms
\[
 \frac{2v_b}{Q(D)}=\frac{2Q(E+D)}{Q(D)}
\]
with $E=e-i_b>0$, $D\ge E+L$, $D\le2d$, and the pairs $(E,D)$ are distinct as $E+D=T-b$.
\end{enumerate}
The last two contributions together cost at most $F_1+J_1$ per unit of $u$-mass outside the prefix. Thus the total is bounded by $M\sum_{t\in A_s}u_t$ at every level. Integration gives $\sum_b v_b c_b\le M\sum_i u_i z_i=M p_{00}$.

\smallskip
\noindent\emph{Concluding the rank assertions.}
This argument works separately at each active generating degree. Equation \eqref{restinc} gives maximal rank modulo $x^a$, and Lemma~\ref{special} and cancellation give the statements for $G$. For the series use the coefficient formula of the proof of Theorem~\ref{fixedmain}, since the tested interval ends strictly before $2d$. Taking $a>2d$ gives the ambient maps. With the stated count in common degree the ambient target vanishes by $2d-H$, so finitely many powers of a fixed linear form suffice to give the strong Lefschetz property in all degrees.
\end{proof}

\subsection{An explicit bound for the degree shift}

The double sum in \eqref{FJ} is convenient for finite parameters. To make $H$ uniform when $d$ varies with $m$ we use only the pairs actually selected in \eqref{nonprefix}.

\begin{theorem}\label{uniformH}
Fix $\kappa>0$ and put
\[
 \alpha=\frac{\kappa}{1+\kappa},\qquad
 \beta=\frac{2\kappa}{1+2\kappa},\qquad
 \theta=1-\frac1{(1+2\kappa)^2}.
\]
Choose integers $H>L\ge1$ such that
\begin{align}
 2(1+\kappa)^2\alpha^L &\le1,\notag\\
 (1+2\kappa)\beta^{H-L-1}
 +\left(2(1+2\kappa)+\frac4{1-\theta}\right)\alpha^L &\le1 .
 \label{uniformLH}
\end{align}
For $m>2(L+1)+L(L+1)$ and $H\le d\le\kappa(m-1)$ all conclusions of Theorem~\ref{finiteprop} hold with this $H$, without assuming \eqref{finiteLH}.
\end{theorem}

\begin{proof}
The choices exist since $\alpha,\beta<1$. First increase $L$ until the first inequality holds and the second term in the second inequality is strictly below one. Then increase $H$. We have
\[
 \frac d{d+m-1}\le\alpha,\qquad
 \frac{Q(t-1)}{Q(t)}=\frac t{t+m-1}\le\beta\quad (1\le t\le2d).
\]
In particular the first condition in \eqref{finiteLH} holds. The local estimate \eqref{nonprefix} and the preceding interval argument reduce the problem to controlling the two contributions outside the prefix by $R_0=Q(T)/Q(e)\le M$.

For the direct contribution to any component starting at $p>0$, write $w=e-p$. The sequence $Q(2w+L+1)/Q(w)$ increases for integral $w\ge0$. Indeed by \eqref{step} it can fail to increase at a positive $w$ only when $w(m-2(L+1))\le L(L+1)$, excluded by the bound on $m$. Since $N(j)=(1+j/m)Q(j)$ and $2w+L+1\le T\le2d$,
\[
 \frac{N(2w+L+1)}{Q(w)}
 \le(1+2\kappa)\frac{Q(2e+L+1)}{Q(e)}
 \le (1+2\kappa)\beta^{H-L-1}R_0 .
\]

For the extra contribution sum $2v_b/Q(D)$ only over the selected $i_b<e$. When $b\le h-L$ the denominator satisfies $D=D_0-b+i_b\ge e+L$. This part is at most
\[
 \frac{2N(T)}{Q(e+L)}
 \le 2(1+2\kappa)\alpha^L R_0,
\]
using $e+L\le d$. When $b>h-L$ the smallest eligible index is
\[
 i=\min\{e,\lceil(b-h+L)/2\rceil\}.
\]
If $i=e$ there is no extra term. Otherwise decreasing $i_b$ to $i$ does not decrease the ratio $v_b/Q(D)$, since the numerator is independent of the choice and $D$ decreases. For each such $i$ there are at most two $b$, namely $h-L+2i-1$ and $h-L+2i$. With $w=e-i$, the corresponding $D$ is $w+L+1$ or $w+L$. Since $Q(w+D)/Q(D)$ decreases weakly in $D$, both ratios are bounded by
\[
 Z(w)=\frac{Q(2w+L)}{Q(w+L)}.
\]

For $1\le w\le e$ put $D'=w+L$ and $l=m-1$. Direct division gives
\begin{align*}
 \frac{Z(w-1)}{Z(w)}
 &=\frac{(w+D')(w+D'-1)(D'+l)}
 {(w+D'+l)(w+D'+l-1)D'}\\
 &\le\left(\frac{2D'}{2D'+l}\right)^2\frac{D'+l}{D'}
 =1-\frac{l^2}{(2D'+l)^2}\le\theta.
\end{align*}
The two factors of the form $t/(t+l)$ are at most their value at $2D'$, and $D'\le d\le\kappa l$. Thus the remaining contribution is at most
\[
 4\sum_{w=0}^e Z(w)\le\frac{4 Z(e)}{1-\theta}
 \le\frac{4\alpha^L}{1-\theta}R_0 .
\]
Here $2e+L\le T$ and $Q(e)/Q(e+L)\le\alpha^L$. Adding the three bounds gives at most $R_0$ by \eqref{uniformLH}. The integration and incidence argument of Theorem~\ref{finiteprop} now applies.
\end{proof}

\begin{example}
For all $m\ge73$ and $14\le d\le m-1$ one may use $H=14$ and $L=7$. Indeed $\kappa=1$ gives $\alpha=1/2$, $\beta=2/3$ and $\theta=8/9$. The first left side is $8/128$ and the second is $3(2/3)^6+42/128<1$. Also $2(L+1)+L(L+1)=72$. Thus the bound on the target degree is $2d-14$, independently of the equation being prescribed and of the characteristic.
\end{example}

If $d/m\to\kappa_0\in(0,\infty)$, choose any $\kappa>\kappa_0$. Eventually $H\le d\le\kappa(m-1)$. The sufficient common-degree count $\lceil N(2d-H)/N(d-H)\rceil$ now has logarithm divided by $m$ tending to $\Phi(2\kappa_0)-\Phi(\kappa_0)<\log2$ by the proof of Corollary~\ref{asym}. Thus it gives the strong Lefschetz property with a count exponentially smaller than $2^m$ in this regime. The comparison to the dimension threshold for vanishing by $2d-1$ also remains valid, since $H$ is fixed.

\section{One tuple and every equation of a given degree}\label{variable}

The previous results let us fix any finite list of equations before choosing the generators. A different question is whether a single general tuple works simultaneously for every equation of degree $a$. The parameter space of such equations up to scale has dimension $N(a)-1$. We show how to pay for these parameters by additional rank inequalities.

Take $r\ge C_m$ generators of common degree $d$ in $n=m+1\ge3$ variables. For $a\ge1$ fixed and $t\ge d$ define
\begin{equation}\label{variabledata}
 U_t=B_a(t-d),\qquad V_t=B_a(t),\qquad
 L_t=\max\{C_m,V_t/U_t\}.
\end{equation}
All assertions about every $G$ in the next theorem include forms chosen over an algebraic closure \emph{after} the tuple of generators has been chosen.

\begin{theorem}\label{allG}
Let $d\le T<2d-1$.
\begin{enumerate}
\item If
\begin{equation}\label{allsur}
 (T-d+1)(r-L_T)\ge N(a)-1,
\end{equation}
then for a general tuple of generators, $G:A_{T-a}\to A_T$ is surjective for every nonzero $G\in R_a$ simultaneously. Surjectivity for all these forms persists in every higher target degree.
\item If an integer $j\ge0$ satisfies
\begin{equation}\label{allinj}
 t=T+j<2d-1,\qquad V_t\ge r U_t,\qquad Q(j)\ge N(a),
\end{equation}
then for a general tuple of generators, $G:A_{T-a}\to A_T$ is injective for every nonzero $G\in R_a$ simultaneously.
\end{enumerate}
\end{theorem}

The criteria are sufficient. In particular there can be degrees between the two ranges where neither one applies. We prove the dimension estimates for all forms using only homogeneous equations and transcendence degrees.

\subsection{Specialization of the functional bound}

A direct use of Lemma~\ref{special} would produce an open set of tuples depending on the chosen $G$. Instead we need a bound for the entire set of functionals of bounded rank, uniform in the coefficients of $G$.

\begin{lemma}\label{degeneration}
Let $F$ be a field, $u$ an indeterminate, and let finitely many polynomials over $F[u]$ be homogeneous in the variables $Y=(Y_1,\ldots,Y_s)$, with degrees taken in $Y$. Suppose that at $u=0$ each solution $y$ over every field extension of $F$ satisfies $\trdeg_F F(y)\le b$, where $b$ is a nonnegative integer. Then every solution over an extension of $F(u)$ satisfies $\trdeg_{F(u)} F(u,y)\le b$.
\end{lemma}
\begin{proof}
We may assume $b<s$. Write $I_0\subset F[Y]$ for the homogeneous ideal at zero. If it is the unit ideal the same holds at the generic parameter by homogeneity, so suppose it is proper. For any subset of $b+1$ variables there is a nonzero polynomial in just those variables belonging to $I_0$. Otherwise invert all nonzero polynomials in that subset of variables in $F[Y]/I_0$. The resulting ring is nonzero, and a residue field at any maximal ideal would give a solution in which the chosen variables are algebraically independent. This contradicts the hypothesis. We can take each of these finitely many polynomial relations homogeneous by passing to a nonzero homogeneous component.

Fix a monomial order and choose an integer $D$ larger than all exponents in these relations. Modulo $I_0$, monomials of total degree at most $l$ are spanned by those in which at most $b$ of the individual exponents reach $D$. Indeed a monomial with $b+1$ such exponents is divisible by the leading monomial of the corresponding relation. Reduction strictly lowers the monomial at fixed total degree, so it terminates. Choosing the exceptional variables and the bounded exponents first shows that the dimension through degree $l$ is $O((l+1)^b)$.

For each degree $j\le l$ consider the matrix whose columns are the coefficient vectors of the given equations times all monomials making their total $Y$-degree equal to $j$. Over $F(u)$ its rank is at least its rank at zero. These columns span the degree-$j$ ideal component in each case. Thus the same upper bound on the cumulative quotient dimension holds over $F(u)$. A solution with $b+1$ independent coordinates would give at least $\binom{l+b+1}{b+1}$ independent monomials in this quotient for every $l$, a contradiction.
\end{proof}

\begin{lemma}\label{variableq}
Work over an algebraically closed field $F$. Suppose $d\le t<2d-1$, $e=t-d$ and $2d-t\ge H(e)$. Let $0\ne G\in R_a$ over $F$, and let $\lambda$ over an extension of $F$ annihilate $G R_{t-a}$. If its pairing on $R_e\times R_d$ has rank at most $q$, then
\[
 \trdeg_F F(\lambda)\le L_t q.
\]
\end{lemma}
\begin{proof}
For $G=x^a$ this follows from Proposition~\ref{refined}, including the case $a>t$, where replacing $a$ by $t+1$ changes none of the spaces involved. Normalize $G$ as in Lemma~\ref{special} and take $G_u=G(x,ux_2,\ldots,ux_n)$. The conditions on the coordinates of a functional are homogeneous linear equations expressing annihilation of $G_u R_{t-a}$ and the minors of size $q+1$ of its pairing matrix. Apply Lemma~\ref{degeneration} with $b=\lfloor L_t q\rfloor$. For a solution at $G$, adjoin $u$ transcendental over its coordinate field and change coordinates by the corresponding invertible diagonal transformation over $F(u)$. This gives a solution at $G_u$ of the same transcendence degree over $F(u)$ as the original over $F$. Thus the bound for the generic parameter proves the assertion for $G$.
\end{proof}

\subsection{A rank bound from the absence of common zeros}

A functional annihilating the multiples of all the generators can have very small rank only if those generators have a common projective zero. We give a direct argument. The hyperplane step is the small Hilbert function case of Green's restriction theorem \cite{Green,Cav}. It is also the one-linear-form case of the Eakin--Sathaye reduction criterion \cite{ES,Cav}. We prove the step to keep the characteristic assumptions explicit.

\begin{lemma}\label{hyper}
Let $F$ be an infinite field and $D$ a standard graded quotient of a polynomial ring over $F$. If $\dim D_e\le e$ for some $e\ge1$, then multiplication by a general linear form $\ell$ maps $D_{e-1}$ onto $D_e$.
\end{lemma}

\begin{proof}
In the polynomial ring let $W\subseteq R_e^*$ be the dual of $D_e$ and put
\[
 W(\ell)=\{\mu\in W:\mu(\ell R_{e-1})=0\}.
\]
Suppose $W(\ell)$ has positive dimension at a general $\ell$. Choose a nonempty open set $\Omega$ where the defining matrix has constant rank and a fixed minor of that rank is invertible. Row reduction gives a basis for $W(\ell)$ depending rationally on $\ell$ and defined throughout $\Omega$. The case of rank zero uses a constant basis. Let $W_0$ be the span over $F$ of these spaces for $\ell\in\Omega(F)$ and put $s=\dim W_0$. We have $1\le s\le e$.

Choose $s$ independent vectors from this union of bases, each from the basis at some $\ell_i$. By the nonvanishing of a suitable minor, for a nonempty open set of choices $(\ell_1,\ldots,\ell_s)$ the corresponding $s$ basis vectors still span $W_0$. Each chosen vector annihilates $\ell_1\cdots\ell_s R_{e-s}$. Thus every member of $W_0$ annihilates this subspace for a nonempty open set of tuples of linear forms. Evaluation on any fixed last factor is polynomial in the coefficients of the $\ell_i$, so the same vanishing holds for every tuple. These products span $R_e$ by monomial factorization. This forces $W_0=0$, a contradiction.
\end{proof}

\begin{lemma}\label{basepoint}
Suppose the forms $f_1,\ldots,f_r$ of degree $d$ have no common projective zero over an algebraic closure. If $0\le e<d$ and $0\ne\lambda\in R_{d+e}^*$ annihilates $\sum_i f_i R_e$, the rank $q$ of the pairing on $R_e\times R_d$ is at least $e+1$.
\end{lemma}

\begin{proof}
We can extend scalars to an algebraically closed field. Put $t=d+e$. The spaces $K_j(\lambda)$ for $0\le j\le t$, together with all higher components, form a homogeneous ideal $K$ by multiplication of test forms. Set $D=R/K$. By transposition $\dim D_e=\dim D_d=q>0$ and each $f_i\in K_d$. If $e=0$ this suffices.

Assume $q\le e$. By Lemma~\ref{hyper} some $\ell$ gives $D_e=\ell D_{e-1}$. Since $D$ is generated in degree one, this surjectivity persists in every higher degree. The dimensions at $e$ and $d$ agree, so each multiplication by $\ell$ from $D_e$ through $D_d$ is an isomorphism. In particular the endomorphisms
\[
 T_i=(\ell:D_e\to D_{e+1})^{-1}\circ(x_i:D_e\to D_{e+1})
\]
are defined. They commute. Indeed write $v=\ell w$ with $w\in D_{e-1}$. Then $T_jv=x_j w$, whence $\ell T_i T_j v=x_ix_j w=\ell T_j T_i v$. Injectivity of $\ell$ proves commutativity.

Choose a nonzero simultaneous eigenfunctional $\psi\in D_e^*$ of the transposes, with eigenvalues $\xi_i$. Such a functional exists by taking an eigenspace of the first transpose, which is invariant under the others, and iterating. If $\ell=\sum_i c_i x_i$ then $\sum_i c_i T_i=1$, so $\ell(\xi)=1$. For all $w\in D_{e-1}$,
\[
 \psi(x_i w)=\psi(T_i(\ell w))=\xi_i\psi(\ell w).
\]
Replacing one variable at a time by $\ell$ shows that on degree-$e$ polynomials $\psi$ is evaluation at $\xi$ times $\psi(\ell^e)\ne0$. In each degree $j$ from $e$ through $d$ transport $\psi$ by the inverse of $\ell^{j-e}:D_e\to D_j$. These transported functionals still give evaluation times the same scalar. To check this for $j>e$, write an arbitrary element of $D_{j-1}$ as $\ell^{j-1-e}v$ with $v\in D_e$, and use $x_i v=\ell T_i v$. The functional in degree $j$ on $x_i\ell^{j-1-e}v$ therefore equals $\xi_i\psi(v)$, proving the assertion inductively.

Every element of $K_d$ now vanishes at the nonzero point $\xi$. This includes all the $f_i$, contrary to the hypothesis.
\end{proof}

\subsection{Proof of the simultaneous assertions}

\begin{proof}[Proof of Theorem~\ref{allG}]
Let $F$ be an algebraic closure of the ground field. Give the $f_i$ independent coefficient coordinates $c$ over $F$, numbering $D_*=rN(d)$. These forms have no common projective zero over any extension. Indeed $r\ge C_m\ge2^m\ge n$, and specializing the first $n$ to $x_1^d,\ldots,x_n^d$ gives spanning in degree $n(d-1)+1$, a condition witnessed by a nonzero minor.

Allow $G$ to be chosen over any extension of $F(c)$. Normalize one nonzero coefficient to one. Over an algebraically closed overfield let $F'$ be the algebraic closure of $F(G)$ there. Then $\trdeg_F F'\le N(a)-1$, so
\[
 \trdeg_{F'}F'(c)\ge D_*-(N(a)-1).
\]
Take a target $d\le t<2d-1$ with $2d-t\ge H(t-d)$. Suppose the cokernel of $M_t(G)$ has dimension $\beta>0$. Take a vector $\lambda$ in its annihilator with independent coordinates in an annihilator basis over $F'(c)$, adjoining indeterminates as necessary. If $q$ is its pairing rank, Lemma~\ref{variableq} over $F'$ gives
\begin{align*}
 D_*-(N(a)-1)+\beta
 &\le\trdeg_{F'} F'(c,\lambda)\\
 &\le L_t q + D_*-r q .
\end{align*}
The last term counts the independent linear equations on the coefficient blocks over $F'(\lambda)$, exactly as in Lemma~\ref{count}. Thus
\begin{equation}\label{budget}
 \beta\le N(a)-1+(L_t-r)q,\qquad t-d+1\le q\le U_t ,
\end{equation}
using Lemma~\ref{basepoint} and passage to $B_G$.

\smallskip
\noindent\emph{Surjectivity.}
Take $t=T$. If $2d-T<H(T-d)$, the proof of Theorem~\ref{fixedmain} gives $A_T=0$. Otherwise \eqref{allsur} and the lower bound on $q$ in \eqref{budget} exclude a positive cokernel. Therefore $M_T(G)$ is onto for every $G$ in question, which gives the desired multiplication statement. The quotient by $G$ remains zero in every higher degree.

\smallskip
\noindent\emph{Injectivity.}
Take $t=T+j$ as in \eqref{allinj}. Here $2d-t\ge H(t-d)$ necessarily. In fact
\[
 \frac{V_t}{U_t}\le\frac{N(t)}{N(t-d)}
\]
because $N(v-a)/N(v)$ is nondecreasing for $v\ge0$ by the product formula. A failure of $2d-t\ge H(t-d)$ would make the right side strictly less than $2^m\le r$, contradicting \eqref{allinj}. Hence \eqref{budget} is available and $L_t=V_t/U_t\ge r$. It follows that any positive cokernel satisfies
\[
 \beta\le N(a)-1+V_t-rU_t .
\]

Suppose a nonzero kernel vector exists for $M_T(G)$. Choose coordinates making $G$ monic in $x$ up to a scalar. Then $B_G$ is free over $S$ with basis $1,x,\ldots,x^{a-1}$ by monic division. Multiplying the kernel vector by the degree-$j$ monomials in $S$ gives $Q(j)$ independent vectors in the kernel of $M_t(G)$. Indeed a nonzero vector in a free module over a domain has zero annihilator. Consequently
\[
 \beta\ge V_t-rU_t+Q(j)\ge V_t-rU_t+N(a)>0 ,
\]
a contradiction. This proves injectivity of $M_T(G)$ and hence of multiplication by $G$ on $A$.

\smallskip
\noindent\emph{An open set over the ground field.}
We have excluded failure of the indicated restricted tuple ranks over every extension of the rational function field of the coefficients. To make the passage to general tuples explicit, work on each of the finitely many charts normalizing a nonzero coefficient of $G$ to one. Failure of the required rank of $M_T(G)$ is expressed by vanishing minors after adjoining the columns of $G R_{T-a}$, as in Lemma~\ref{special}. The equations have coefficients polynomial in $c$. Over $k(c)$ they generate the unit ideal on the chart. Otherwise a residue field at a maximal ideal would give a solution over an extension, which could then be placed together with an algebraic closure of $k$ in an overfield. Clearing denominators in an expression for one produces a nonzero polynomial in $c$ whose nonvanishing excludes every such solution. The product over the finitely many charts is still nonzero. This gives one nonempty open set defined over $k$ with the required simultaneous property.
\end{proof}

\begin{example}\label{uniformexample}
In four variables take $24$ general forms of degree $30$. The table in Example~\ref{jordanex} gives $C_3=20$. Consider every quadric at once. Here $N(2)=10$, $Q(3)=10$ and
\[
 B_2(t)=\binom{t+3}3-\binom{t+1}3=(t+1)^2\qquad(t\ge0).
\]
At $t=36$ we have $V_t=1369>24\cdot49=rU_t$. With $j=3$, Theorem~\ref{allG} gives simultaneous injectivity in target degree $33$. The same $t$ and larger $j$ give every smaller target degree down to $30$ as well. Below $30$ the assertion holds in the polynomial ring. At $T=37$ we have $L_T=1444/64=361/16$ and
\[
 (T-d+1)(r-L_T)=8(24-361/16)=23/2>9.
\]
Thus every nonzero quadric acts surjectively into degree $37$ and all higher degrees. This is a nontrivial assertion about a nonzero target, since $\dim A_{37}=9880-24\cdot120=7000$. The two simultaneous criteria here leave target degrees $34,35,36$ undecided. For a quadric specified in advance, Theorem~\ref{fixedmain} gives maximal rank in all three.
\end{example}

\section{Ranks along prescribed chains of forms}\label{chains}

We finish by recording the graded information carried by the simultaneous fixed-equation results. For a single linear form, the relation between strong Lefschetz and the conjugate partition of the Hilbert function is classical. See Iarrobino, Macias Marques and McDaniel \cite[Prop.~2.10]{IMM}. For higher degree there are separate strings in each residue class. More generally we may prescribe different multipliers at successive steps of a finite chain.

\begin{proposition}\label{chainsprop}
Assume the hypotheses on the generating degrees of Theorem~\ref{fixedmain}. Fix integers $0\le t_0<t_1<\cdots<t_s$ and nonzero forms $G_i$ of degrees $t_i-t_{i-1}$, $1\le i\le s$. For a general tuple of generators consider the chain
\[
 A_{t_0}\xrightarrow{G_1} A_{t_1}\xrightarrow{G_2}\cdots
 \xrightarrow{G_s} A_{t_s}.
\]
Write $h_i=\dim A_{t_i}$. For each $1\le l\le\max_i h_i$, the set $I_l=\{i:h_i\ge l\}$ is an interval of indices. There are bases in which the chain is a direct sum of one string on each $I_l$. A string on $[p,q]$ has a basis vector at each index from $p$ to $q$, carried to the next basis vector by each intervening map, and zero at all other indices.
\end{proposition}

\begin{proof}
Prescribe the finite list of all consecutive products $G_{i+1}\cdots G_j$ with $i<j$. Each product is nonzero in the polynomial ring. By Theorem~\ref{fixedmain} the corresponding composite from index $i$ to $j$ has rank $\min(h_i,h_j)$. For any index $k$ between them the rank is at most $h_k$. This proves that each $I_l$ is an interval.

To see the decomposition directly, put $V=\bigoplus_i A_{t_i}$ and let $Z$ be the endomorphism carrying each summand to the next by the indicated arrow and vanishing at the last index. Regard index $i$ as degree $i$ for this argument. If $V\ne0$, choose a homogeneous vector $v$ with maximal string length $b$, so $Z^{b-1}v\ne0$ and $Z^b=0$ on $V$. Such a homogeneous vector exists by taking a component of a vector with maximal length. Choose a linear functional $\lambda$ supported in the terminal index of this string with $\lambda(Z^{b-1}v)=1$. The map
\[
 w\longmapsto\sum_{i=0}^{b-1}\lambda(Z^{b-1-i}w)Z^i v
\]
preserves degree, fixes the string and commutes with $Z$. The last property follows by shifting the index and using $Z^b=0$. Its kernel is a graded invariant complement, so induction gives a decomposition into strings.

The rank between any two indices is the number of intervals containing both. If two intervals were incomparable by inclusion, there would be two indices each covered by one of them but missed by the other. The rank between these indices would be strictly smaller than both endpoint dimensions. Hence the intervals are nested. Ordering them by decreasing inclusion, the $l$th interval consists exactly of the indices where the dimension is at least $l$. This proves the formula, including multiplicities of equal intervals.
\end{proof}

In fact the proposition applies whenever all required products have the maximal-rank property on the chosen quotient. Under the hypotheses of Theorem~\ref{finiteprop} or \ref{uniformH} it applies to chains ending at or before $2d-H$, and to arbitrary chains if the ambient quotient vanishes by that degree.

\begin{corollary}\label{jordantype}
Under the hypotheses of Theorem~\ref{fixedmain}, fix a nonzero $G\in R_a$, $a\ge1$. For a general tuple write $h(t)=\dim A_t$ as given by \eqref{series}. The Jordan block lengths for multiplication by $G$ on $A$ are the positive numbers
\begin{equation}\label{lengths}
 \#\{j\ge0:h(b+ja)\ge l\},\qquad
 0\le b<a,\quad l\ge1 ,
\end{equation}
counted with multiplicity. The initial degree of the corresponding block is the least $b+ja$ counted in \eqref{lengths}.
\end{corollary}
\begin{proof}
Take one chain of degrees $b,b+a,\ldots$ up to the last nonzero component for each residue $b$. Use the multiplier $G$ on every arrow. Apply Proposition~\ref{chainsprop} and intersect the finitely many resulting opens. The strings are precisely Jordan blocks, since the next graded piece in each chain is zero when the chain terminates.
\end{proof}

\begin{example}
Return to the six sextics of Example~\ref{jordanex}. For a fixed linear form the Hilbert function gives the following numbers of Jordan blocks.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Length & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\
Multiplicity & $1$ & $3$ & $3$ & $5$ & $1$ & $3$ & $3$ & $2$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
For a prescribed cubic the three relevant sequences are $(1,10,22)$, $(3,15,18)$ and $(6,21,9)$. Their contributions to lengths $1,2,3$ are respectively $(12,9,1)$, $(3,12,3)$ and $(12,3,6)$. In total there are $27$ blocks of length one, $24$ of length two and $10$ of length three. The sum of the lengths is $105$, the dimension of $A$, and the number of blocks is $61$, the dimension of $A/GA$. These computations work simultaneously for any prescribed finite list of linear forms and cubics. The list may include a linear form together with its cube.
\end{example}

\subsection{A specialization over the two-element field}

The infinite-field hypothesis ensures that the nonempty opens used above have rational points. It leaves open whether a given open has points over a particular finite field. For the example of six ternary sextics we can answer this directly, without extending the two-element field. We record enough data to repeat the calculation by binary elimination.

Order the monomials $x_1^i x_2^j x_3^{t-i-j}$ of degree $t$ by decreasing $i$ and, within each $i$, decreasing $j$. Number them from $0$ to $\binom{t+2}2-1$ and denote the monomial of index $l$ by $m_{t,l}$. For a nonnegative integer $c<2^{28}$ let
\[
 f(c)=\sum_{l=0}^{27}\left(\left\lfloor c/2^l\right\rfloor\bmod 2\right)m_{6,l}
 \quad\text{in }\mathbb F_2[x_1,x_2,x_3].
\]
Take the six values
\[
 167208900,\quad 68570499,\quad 199121929,\quad
 96243643,\quad 213458147,\quad 185340413.
\]
\begin{samepage}
Let $r_t$ be the rank of all $m_{t-6,j}f(c)$ in degree $t$. Let $r_{t,a}$ be the rank after adjoining the monomials divisible by $x_1^a$. The table gives the ranks in each required degree.
\nopagebreak
\begin{center}
\begin{tabular}{@{}rrr l@{}}
\toprule
$t$ & $\dim R_t$ & $r_t$ & $r_{t,1},\ldots,r_{t,t}$\\
\midrule
$6$ & $28$ & $6$ & $27,21,16,12,9,7$\\
$7$ & $36$ & $18$ & $36,36,33,28,24,21,19$\\
$8$ & $45$ & $36$ & $45,45,45,45,45,42,39,37$\\
$9$ & $55$ & $55$ & $55,55,55,55,55,55,55,55,55$\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
Here is the exact elimination rule for all entries. Start with an empty list of pivots indexed by the monomial numbers in degree $t$. For each of the six integers $c$ and each degree-$(t-6)$ monomial, form the set of indices of its products with the $m_{6,l}$ selected by the binary digits of $c$. For a nonempty set, take its largest index $p$. If a pivot is stored at $p$, replace the set by its symmetric difference with that pivot and repeat. Otherwise store the set at $p$ and go to the next input. Empty sets are discarded. Count the stored pivots for $r_t$. For each $r_{t,a}$ independently start from a copy of this table and process also the singleton sets corresponding to $i\ge a$. The rule is row addition over $\mathbb F_2$ and gives distinct leading terms for the stored rows.

Thus the quotient has the Hilbert function of Example~\ref{jordanex}, with zero target from degree nine on. Moreover $r_{t,a}-r_t=\min\{\dim A_{t-a},\dim A_t\}$ in each displayed case. Before degree six all these multiplications are injective whenever the source is nonzero. Hence $x_1$ is strong Lefschetz already over $\mathbb F_2$ for this tuple. This finite specialization plays no role in the general proofs.

\subsection{Scope of the conclusions}

The count $2^m$ in Theorem~\ref{main} is sharp for degree-independent vanishing before $2d$. It is not asserted to be the smallest count implying the Hilbert series formula. The numbers $C_m$ of Section~\ref{strong} likewise bound a sufficient count for the strong Lefschetz property, with no matching necessity claim. Theorem~\ref{uniformH} explains why these two degree-independent bounds should be distinguished from bounds in which the degree and the number of variables vary together.

The full series below the critical count can involve nonzero coefficients at and beyond the degrees of pair relations. Section~\ref{subcritical} controls the interval preceding those relations under an explicit size condition, and Section~\ref{module} allows some earlier equations through a regular sequence. Neither assertion determines all the later relations for an unrestricted tuple. Similarly, the finite chains in Proposition~\ref{chainsprop} are chosen in advance. For forms chosen after the generators, the simultaneous conclusion proved here is Theorem~\ref{allG} with its stated numerical margins.

\microtypesetup{expansion=false}

\end{document}